\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Sym}{\mathbb S}
\newcommand{\R}{\mathbb R}
\newcommand{\cD}{\mathcal D}
\title{Sharp gaps in adaptive dimension certification\texorpdfstring{\\}{ }for positive three-moment realizations}
\author{Atsuo Sadahiro}
\date{12 December 2026 \\ \small Bridge-P1, v1.0.0}
\begin{document}
\maketitle
\begin{abstract}
We study the least state dimension of a strictly positive symmetric realization of three matrix moments when the middle moment lies in a L\"owner interval. A full-interval adaptive positive-subspace certificate may underestimate this dimension. We prove an order-constrained rank repair and classify every attainable pair of true and adaptive additional dimensions $(k,q)$: $0\le q\le k\le p$, $2k-q\le p$, and $q=0\Rightarrow k=0$. The maximum gap is $\lfloor(p-1)/2\rfloor$. At prescribed width rank $r$ and fixed-null coupling rank $s$, the attained maximum is $\min\{r-s,\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor\}$. Rational constructions establish sharpness. Appendices give quantitative stability, correction-budget profiles, non-unit jumps and necessary conditions for larger jumps. The seven-channel maximum single jump remains open. The model is state-only with three moments.
\end{abstract}
\section{Model and results}
For real symmetric matrices $U,V$, write $U\preceq V$ if $V-U$ is positive semidefinite. Write $n_+(U)$ for the number of strictly positive eigenvalues, counting multiplicities. We fix a channel number $p\ge1$, symmetric matrices $A\succ0,C$, and endpoints $0\prec L\preceq B$ in $\Sym^p$. A realization of $(A,X,C)$ consists of $T=T^\top\succ0$ in $\Sym^n$ and $V\in\R^{n\times p}$ with
\begin{equation}\label{eq:moment}
 V^\top V=A,\qquad V^\top TV=X,\qquad V^\top T^2V=C,\qquad L\preceq X\preceq B.
\end{equation}
The state dimension counts all rows of $V$, not the number of distinct eigenvalues of $T$. Here and throughout, the term midpoint refers to an admissible middle moment, not necessarily $(L+B)/2$. We impose no spectral cap, further moments, geometry, or additional boundary storage. We assume the interval contains at least one realizable midpoint.

Replacing $V$ by $VA^{-1/2}$ and congruencing all moments and endpoints by $A^{-1/2}$ reduces to $A=I$. We use these whitened coordinates throughout; original-coordinate residuals are $C-XA^{-1}X$. Set
\begin{equation}
 \mathcal I=[L,B],\qquad S(X)=C-X^2,\qquad \mathcal F=\{X\in\mathcal I:S(X)\succeq0\}.
\end{equation}
For the later refinements, write $n_-(U)$ for the number of strictly negative eigenvalues and define the correction-budget profile
\[
 h_b=\min_{X\in\mathcal I,\ n_-(S(X))\le b}n_+(S(X)),\qquad 0\le b\le p.
\]
In particular $h_0=k$ and $h_p=q$ with the counts defined below. The equivalent PSD-correction formulation is established in Appendix~\ref{sec:budget}.
The interval is compact. The Gram matrix $G(X)=\begin{pmatrix}I&X\\X&C\end{pmatrix}$ is positive semidefinite precisely on $\mathcal F$.

\begin{theorem}[Exact realization and adaptive count]\label{thm:counts}
For a fixed $X\in\mathcal I$, a realization exists if and only if $S(X)\succeq0$, and its least dimension is $p+\rank S(X)$. Define
\begin{equation}\label{eq:kq}
 k=\min_{X\in\mathcal F}\rank S(X),\qquad q=\min_{X\in\mathcal I}n_+(S(X)).
\end{equation}
Then the least dimension over the interval is $n_{\min}=p+k$. The best full-interval finite adaptive positive-subspace certificate has dimension $r_{\rm ad}=p+q$.
\end{theorem}
\begin{theorem}[Feasible-dominated inertia formula]\label{thm:exact}
Define $\cD=\{X\in\mathcal I:\exists K\in\mathcal F,\ K\preceq X\}$. Then
\begin{equation}\label{eq:exact} n_{\min}=p+\min_{X\in\cD}n_+(S(X)).\end{equation}
Membership in $\cD$ is semidefinite feasibility in $K$. In particular, if $L\in\mathcal F$, then $r_{\rm ad}=n_{\min}$.
\end{theorem}
\begin{theorem}[Complete count classification]\label{thm:classification}
For each $p\ge1$, the attainable integer pairs $(k,q)$ over all feasible bands are exactly
\begin{equation}\label{eq:lattice}
0\le q\le k\le p,\qquad 2k-q\le p,\qquad q=0\Longrightarrow k=0.
\end{equation}
Every such pair is attained by rational input matrices, including a band with $B-L\succ0$ and a midpoint $Y$ with $L\prec Y\prec B$ and $S(Y)\succ0$. In particular,
\begin{equation}\label{eq:gap}
\max(k-q)=\left\lfloor\frac{p-1}{2}\right\rfloor.
\end{equation}
\end{theorem}
Theorem~\ref{thm:coupling-sharp} below refines the worst-case gap by both the rank of the width and the rank of its coupling to fixed null residual directions. Theorem~\ref{thm:extremal-profile} gives exact correction staircases for every attainable endpoint pair. Theorem~\ref{thm:nonunit} disproves the universal unit-step property, and Theorems~\ref{thm:absorb}--\ref{thm:graph-band} give further budget and geometry reductions. The classification concerns positive counts of an entire independent interval, not just realizable tests. The exact formula \eqref{eq:exact} eliminates the gap by changing the test domain; it does not imply an efficient outer minimization. In what follows all continuum assertions are proved analytically. The accompanying exact rational checks are finite consistency evidence.

\subsection{Relation to existing work and contribution boundary}
The spectral theorem relates \eqref{eq:moment} to finitely atomic matrix-valued Stieltjes measures: if $T=\sum_a t_a P_a$, then the atoms $t_a>0$ have weights $Q_a=V^\top P_aV\succeq0$. Conversely, positive weights $Q_a=E_a^\top E_a$ with $\rank Q_a$ rows in $E_a$ give a realization by stacking the $E_a$ and taking $T=\diag(t_a I_{\rank Q_a})_a$. Thus the relevant dimension is the minimum total atomic multiplicity $\sum_a\rank Q_a$, not the atom count. Minimal matrix-valued representing measures and rank-preserving Hankel extensions are established topics; see Kimsey and Trachana \cite{kimsey}, and the univariate Stieltjes solution theory of Fritzsche et al.\ \cite{stieltjes}. Matrix intervals also occur in the parametrization of admissible moment extensions for Hausdorff sequences \cite{hausdorff}. Here the interval is external uncertainty in the middle moment; it can contain data that fail the Gram positivity condition. We use the elementary fixed-triple realization as background, not as a priority claim about moment problems.

The rank and positive-inertia objectives are closely related to the matrix optimization literature. Tian studies extremal ranks and inertias of quadratic matrix functions \cite{tianquad} and affine Hermitian functions under rank or positivity restrictions \cite{tiansurvey,tianlmi}. In particular our $C-X^2$ is a special quadratic function. Yao \cite{yaoquad} studies the related quadratic function under two consistent linear matrix equations (Theorems 5--6). A nontrivial bounded L\"owner interval cannot itself be an affine solution set of linear equations, or a linear image of one: a nonempty affine set with two points contains their whole line. Thus the equality-only domain does not directly encode this band. This observation does not rule out constrained lifts or other reductions. The optimization domain and the requirement to compare two different minima matter: one is over the whole symmetric two-sided L\"owner interval, the other additionally imposes positive semidefiniteness. Unconstrained quadratic extrema alone do not yield a comparison of these two counts. Rank reduction for LMIs, rank bounds at extreme SDP points, and trace/nuclear-norm heuristics are well established \cite{ai,pataki,fazel}. Our use of a trace-minimizer is to bound the rank of its lower slack in terms of the residual nullity, not to claim that minimizing trace solves the rank-minimization problem.

The proof uses classical ingredients. The inertia identity is Schur-complement inertia additivity \cite{haynsworth}; comparison for matrix Riccati equations has a substantial literature \cite{royden,freiling}. The common lower clip is a particular maximal lower bound, with the rank identities in Stott's general characterization \cite[Theorem~3.1]{stott}. We retain short proofs for self-containment, not as new general Riccati, inertia, or order-theoretic results. Adjustable robust conic optimization \cite{zhen} likewise distinguishes decisions depending on uncertainty from fixed decisions; our finite adaptive family is a positivity certificate, not an adjustable control law or a complexity claim.

The specific contribution candidates are the order-constrained repair with a positive-inertia rank cap (Theorem~\ref{thm:repair}), the feasible-dominated exact formula (Theorem~\ref{thm:exact}), and the joint count classification (Theorem~\ref{thm:classification}) with rational sharp examples and quantitative widening. A targeted literature search has identified related results and exact overlap for supporting lemmas, but has not established priority for these candidate statements. No claim that the results are the first of their kind is made. The shorted operator used in Lemma~\ref{lem:width-reduction} is classical \cite{andersonshort}; the two-projection geometry in Theorem~\ref{thm:graph-band} belongs to classical two-subspace theory \cite{halmos,bottcher}. The product-positivity threshold behind Proposition~\ref{prop:spectral-separation} is part of the established theory of Jordan products and operator angles \cite{strang,gustafson,alikakos}. The specific contributions considered here are the moment-band reductions, preservation of selected optima, budget and coupling bounds, and sharp classification, not these general matrix tools. The comparison in Appendix~\ref{app:lift} refines that boundary; a complete comparison against the broader literature and independent expert assessment remain necessary.

\paragraph{Organization.} Sections 2--6 prove the realization formula, order repair, universal bound and rational sharp examples. The next two sections prove the width- and coupling-resolved classification. Appendix~\ref{sec:widen} supplies the quantitative full-width part of the count theorem; the remaining appendices retain the affine-slice comparison, rank-budget refinements, stability, non-unit examples, and jump obstructions. The open seven-channel question is not an assumption of the classification. All proofs are included in this document.
\section{Gram realization and adaptive quantifiers}
\begin{proof}[Proof of Theorem~\ref{thm:counts}]
At any realization, $G(X)=[V,TV]^\top[V,TV]$ so $S(X)\succeq0$ by the Schur complement, and $n\ge\rank G(X)=p+\rank S(X)$. Conversely let $E\in\R^{r\times p}$ satisfy $E^\top E=S(X)$ with $r=\rank S(X)$. Then
\begin{equation}\label{eq:real}
 T=\begin{pmatrix}X&E^\top\\ E&I_r+EX^{-1}E^\top\end{pmatrix},\qquad V=\binom{I_p}{0}
\end{equation}
has positive Schur complement $I_r$ and gives the required three moments. For $r=0$ take $T=X,V=I$. This proves the exact count.

A finite adaptive certificate of dimension $d$ consists of a finite set of $d$-dimensional subspaces of $\R^{2p}$ such that for every $X\in\mathcal I$, $G(X)$ is strictly positive on at least one member. It implies $d\le n_+(G(X))$ throughout the interval and hence $d\le p+q$ by inertia under Schur complementation. Conversely each $X$ has a positive space of dimension $p+q$. Positivity on a fixed space persists on an open neighborhood of $X$ (and its basis may be approximated by rational vectors). Compactness gives a finite subcover. This establishes the optimal certificate dimension. The quantifier order is $\forall X\,\exists$ member, not $\exists$ member $\forall X$. No measurement protocol is implicit. The integer minima exist because their nonempty images are finite.
\end{proof}

\section{Order-constrained rank repair}
\begin{lemma}[Action compression]\label{lem:compression}
If $D\succeq0$ and $\mathcal V\subset\R^p$, there is $0\preceq D_c\preceq D$ with $D_cv=Dv$ for $v\in\mathcal V$ and $\rank D_c\le\dim\mathcal V$.
\end{lemma}
\begin{proof}
Let $P$ be orthogonal projection onto $D^{1/2}\mathcal V$. Set $D_c=D^{1/2}PD^{1/2}$. The order and action identities are immediate from $0\preceq P\preceq I$ and $PD^{1/2}v=D^{1/2}v$. The rank is at most $\rank P\le\dim\mathcal V$, even if $D$ is singular.
\end{proof}
\begin{theorem}[Rank repair]\label{thm:repair}
Let $0\prec K\preceq X$ and $C\succeq K^2$. Write $j=n_+(C-X^2)$. There is $Y\in[K,X]$ such that $S(Y)\succeq0$ and $\rank S(Y)\le j$.
\end{theorem}
\begin{proof}
First suppose $S(K)\succ0$. If $j=p$ use $Y=K$. Otherwise let $\mathcal V$ be the nonpositive spectral space of $S(X)$, of dimension $p-j$. Compress $D=X-K$ by Lemma~\ref{lem:compression} and set $X_c=K+D_c$. Since $X_cv=Xv$ for $v\in\mathcal V$, the quadratic forms of $S(X_c)$ and $S(X)$ coincide there, so $n_+(S(X_c))\le j$. On $\mathcal N=\ker D_c$ the quadratic form is that of $S(K)$ and is strictly positive. Thus $\dim\mathcal N\le j$. The rank bound on $D_c$ gives the reverse inequality. Consequently $\dim\mathcal N=j$ and $n_+(S(X_c))=j$.

In orthogonal coordinates $\mathcal N\oplus\mathcal N^\perp$ write
\[
 K=\begin{pmatrix}K_{00}&J\\J^\top&M\end{pmatrix},\quad S(K)=\begin{pmatrix}P_0&R\\R^\top&P_1\end{pmatrix},\quad D_c=\diag(0,\bar D),\quad \bar D\succ0.
\]
For $Y(Z)=K+\diag(0,Z)$, the Schur complement of the fixed positive block $P_0$ in $S(Y(Z))$ is
\begin{align}
 f(Z)&=P-FZ-ZF^\top-ZHZ,\label{eq:riccati}\\
 P&=P_1-R^\top P_0^{-1}R\succ0,\quad F=M-R^\top P_0^{-1}J,\quad H=I+J^\top P_0^{-1}J\succ0.\nonumber
\end{align}
Indeed the cross block is $R-JZ$, and the lower block is $P_1-MZ-ZM-Z^2$. For $j=0$ omit the empty block and set $P=S(K),F=K,H=I$. In both cases $f(0)\succ0$ and $f(\bar D)\preceq0$ since the positive count of $S(X_c)$ is exhausted by the first block.

For symmetric $E,Z$ and $\Delta=E-Z$, put $G=F+(E+Z)H/2$. Direct expansion gives $f(E)-f(Z)=-G\Delta-\Delta G^\top$. Thus for a supersolution $E$ and subsolution $Z$ of $Z'=f(Z)$, their difference satisfies
\[
 \Delta'=-G(t)\Delta-\Delta G(t)^\top+Q(t),\quad Q(t)\succeq0.
\]
Variation of constants with the fundamental matrix for $u'=-G(t)u$ expresses $\Delta(t)$ as a congruence of the initial difference plus an integral of congruences of $Q$. Order is preserved. In particular the solution starting from $0$ remains in $[0,\bar D]$ by comparison with the two constant barriers. Polynomial local existence and the compact bound give global existence. Comparing time translates with the solution from zero shows it is nondecreasing in Loewner order. It converges in norm by bounded monotonicity of its quadratic forms and polarization. Integrating the equation over $[t,t+1]$ and taking $t\to\infty$ yields $f(Z_*)=0$ at the limit. The Schur complement then gives $S(Y(Z_*))\succeq0$ of rank $j$, and $K\preceq Y(Z_*)\preceq X_c\preceq X$.

For singular $S(K)$, apply the strict case to $K_\varepsilon=(1-\varepsilon)K$ for $0<\varepsilon<1$. Its residual is at least $(2\varepsilon-\varepsilon^2)K^2\succ0$. The repaired $Y_\varepsilon$ lie between $K_\varepsilon$ and $X$. A subsequential limit as $\varepsilon\downarrow0$ lies in $[K,X]$ with positive semidefinite residual of rank at most $j$ by closedness of the rank cap (vanishing minors). The intermediate $K_\varepsilon$ need not satisfy the original lower band constraint; the final limit does. No monotonicity of matrix squaring has been used.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Membership in $\cD$ requires $L\preceq K\preceq X$ and $G(K)\succeq0$, an affine matrix feasibility problem. The set is nonempty and compact by projection of the compact set of allowed $(K,X)$. Every feasible $X$ belongs to it. Conversely every $X\in\cD$ dominates a feasible $K$, so Theorem~\ref{thm:repair} supplies a feasible $Y$ with rank at most $n_+(S(X))$. Taking minima proves \eqref{eq:exact}. If $L$ is feasible then $\cD=\mathcal I$. More generally equality of the full-interval bound and the true minimum is equivalent to the existence of a full-interval minimizing test in $\cD$.
\end{proof}

\section{Universal upper bound}
\begin{lemma}[Common lower clip]\label{lem:clip}
For $P,Q\succeq0$ there is $0\preceq Z\preceq P,Q$ with $\rank(P-Z)=n_+(P-Q)$ and $\rank(Q-Z)=n_+(Q-P)$.
\end{lemma}
\begin{proof}
On the support of $P+Q$, congruence by its inverse square root makes $P'+Q'=I$. These two matrices commute, and in a simultaneous orthonormal eigenbasis choose the diagonal entries of $Z'$ to be the minima of the paired eigenvalues. Congruence back and extension by zero on the common kernel preserve the asserted ranks and orders. The ranges of $P-Z$ and $Q-Z$ have zero intersection: they are the congruence images of disjoint coordinate supports. A positive semidefinite increment dominated by both must have range in their intersection and hence must vanish. Thus $Z$ is a maximal lower bound, not necessarily a greatest one. The rank identities agree with Stott's Theorem~3.1 \cite{stott}; the special PSD construction is included for convenience.
\end{proof}
\begin{lemma}[Low-rank lower slack]\label{lem:trace}
There exists a feasible trace-minimizer $K$ satisfying $\rank(K-L)+\rank S(K)\le p$.
\end{lemma}
\begin{proof}
First assume strict feasibility of all three constraints $K-L\succeq0$, $B-K\succeq0$, $G(K)\succeq0$. The linear objective $\tr K$ attains its minimum by compactness. The finite-dimensional semidefinite Slater/KKT theorem \cite{boyd} gives positive semidefinite duals $M,N,Z$ with product complementarity and stationarity
\[
 M(K-L)=0,\quad N(B-K)=0,\quad G(K)Z=0,\quad I-M+N-Z_{12}-Z_{12}^\top=0.
\]
Here trace complementarity implies product complementarity for positive semidefinite matrices. From the kernel of $G(K)$, we have $Z=\binom{-K}{I}W(-K,I)$ for $W\succeq0$ with $S(K)W=0$. Stationarity becomes $I-M+N+KW+WK=0$. On $\operatorname{ran}(K-L)$ the quadratic form of $KW+WK$ is strictly negative because $M$ vanishes there and $N\succeq0$. But that form vanishes on $\ker W$. These subspaces have zero intersection, giving $\rank(K-L)\le\rank W\le\dim\ker S(K)$.

Without strict feasibility, perturb all constraints: use $L-\varepsilon I$, $B+\varepsilon I$, $C+\varepsilon I$, with $\varepsilon>0$ small enough that the lower endpoint is positive. Every original feasible point is strictly feasible in the perturbed problem. Trace-minimizers in the perturbed bands have a subsequential limit $K$ by uniform boundedness. Closedness implies original feasibility, and comparison with each original feasible point shows trace minimality. Lower semicontinuity of each rank gives the same paired rank bound in the limit. This proves existence of a suitable minimizer, not a property of every minimizer.
\end{proof}
\begin{proposition}[Instance bound and necessary lattice]\label{prop:upper}
For any feasible $K$ and full-interval minimizing test $X$,
\begin{equation}\label{eq:instance} k-q\le n_+(K-X)\le\rank(K-L).\end{equation}
In particular $2k-q\le p$, and $q=0$ implies $k=0$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:clip} to $P=B-K,Q=B-X$. Put $Y=B-Z$. Then $Y\in\mathcal I$, $Y\succeq K,X$ and $a=\rank(Y-X)=n_+(K-X)$. On $\ker(Y-X)$, the residual quadratic forms for $Y,X$ agree. Intersecting a positive space for $S(Y)$ with this kernel loses at most $a$ dimensions, so $n_+(S(Y))\le n_+(S(X))+a$. Rank repair from $K$ to $Y$ gives $k\le q+a$. The second inequality in \eqref{eq:instance} follows from $K-X\preceq K-L$ and the variational characterization of positive inertia. Choose $K$ from Lemma~\ref{lem:trace}, noting $\rank S(K)\ge k$, to get $k-q\le p-k$.

If $q=0$ take $X$ with $C\preceq X^2$ and any feasible $K$. Positive square-root monotonicity \cite{bhatia} gives $K\preceq C^{1/2}\preceq X$, since $K^2\preceq C\preceq X^2$. The middle matrix is feasible with zero residual, so $k=0$. Finally $0\le q\le k\le p$ is immediate. For $q\ge1$ the bound on $k-q$ is $\lfloor(p-q)/2\rfloor\le\lfloor(p-1)/2\rfloor$; for $q=0$ the gap vanishes.
\end{proof}
\section{Sharpness in every dimension}\label{sec:core}
We now give the rational construction establishing sufficiency in Theorem~\ref{thm:classification}. Let $m\ge1$, $c=2m+1$, and use blocks of sizes $m,m,1$. Put
\begin{gather*}
 d_i=256^{i-1},\quad h=d_m,\quad D_0=\diag(d_i),\quad v=(1/d_i)_{i=1}^m,\\
 (A_0)_{ii}=1/(4d_i),\quad (A_0)_{ij}=1/(d_i+d_j)\ (i\ne j),\\
 t=128(m+1)h,\quad s=1/(256h^2),\quad a=64mh+1,\quad \tau=1/(64h).
\end{gather*}
Here $A_0$ is a construction block, not the zeroth moment. Define
\begin{align}
 K&=\begin{pmatrix}A_0&-(A_0+I)/t&v\\-(A_0+I)/t&I+(A_0+I)/t^2&-v/t\\v^\top&-v^\top/t&a\end{pmatrix},\nonumber\\
 D&=\diag(-D_0,I,0),\quad E=\diag(2sD_0,0,0),\quad F=\diag(0,2sI,0),\nonumber\\
 Q&=\begin{pmatrix}I\\tI\\0\end{pmatrix},\quad R=\begin{pmatrix}-I&I/t&0\\0&0&1\end{pmatrix},\quad W=QQ^\top,\quad S_0=s^2R^\top R,\nonumber\\
 L&=K-E,\quad B=K+F,\quad C=K^2+S_0,\quad X_*=K+sD.\label{eq:core}
\end{align}
\begin{lemma}[Positivity and unique feasibility]\label{lem:exposure}
The matrices in \eqref{eq:core} satisfy $K\succ I/(32h)$, $L\succ\tau I$, $X_*\in[L,B]$, and $K$ is the unique feasible midpoint. Its residual has rank $m+1$, with nonzero eigenvalues at least $s^2$.
\end{lemma}
\begin{proof}
Let $J=\diag(16^{i-1})$. The diagonal of $JA_0J$ is $1/4$ and its off-diagonal entries are bounded by $16^{-|i-j|}$. The off-diagonal row sums are strictly below $2/15$, so $JA_0J\succ (7/60)I$, and $A_0\succ I/(10h)$. Also $\|A_0\|_{\rm row}\le m$, where the maximum absolute row sum bounds the spectral norm for symmetric matrices. The leading $2m$ block $K_t$ differs from $\diag(A_0,I)$ by row norm at most $2(m+1)/t=1/(64h)$. Hence $K_t\succ I/(16h)$. With $\alpha=1/(32h)$ and $b_0=(v^\top,-v^\top/t)^\top$, we have $\|b_0\|^2\le2m$ and $b_0^\top(K_t-\alpha I)^{-1}b_0\le64mh<a-\alpha$. The Schur complement gives $K\succ\alpha I$. Since $\|E\|=2sh=1/(128h)$, the stated margin for $L$ follows. Both slacks at $X_*$ equal $\diag(sD_0,sI,0)$. Moreover $RQ=0$ and $RR^\top=\diag((1+t^{-2})I,1)$ establish the assertions on $S_0$ and $WS_0=0$.

The exposing matrix satisfies, by direct multiplication,
\begin{equation}\label{eq:expose} KQ=( -I,tI,0)^\top,\qquad H=KW+WK=\diag(-2I,2t^2I,0).\end{equation}
For arbitrary $Y\in[L,B]$ set $M=Y-K$, $P=Y-L$, $N=B-Y$. Both slacks are positive semidefinite, $P+N=E+F$, and both annihilate the last coordinate. With $--,++$ denoting the first and second $m$ blocks,
\begin{equation}\label{eq:traceexpose} \tr(HM)=2\tr N_{--}+2t^2\tr P_{++}\ge0.\end{equation}
Equality forces those blocks and the corresponding rows and columns of the slacks to vanish by positivity. Their sum then forces $P=E$, $N=F$, $Y=K$. In particular the argument allows arbitrary coupled perturbations in the Loewner interval. By expansion,
\begin{equation}\label{eq:exposure} \tr(WS(Y))=-\tr(HM)-\tr(WM^2).\end{equation}
The last trace is nonnegative before its minus sign; a feasible $Y\ne K$ would give a negative left side despite both factors being positive semidefinite. Thus $K$ is the unique feasible midpoint, with residual $S_0$.
\end{proof}
\begin{lemma}[A one-positive test]\label{lem:test}
For the same construction $n_+(S(X_*))=1$.
\end{lemma}
\begin{proof}
Let $\mathbf 1$ be the $m$-component ones vector. Compare $KD+DK$ with
\[
 M_\infty=\begin{pmatrix}\tfrac12 I-\mathbf1\mathbf1^\top&0&-\mathbf1\\0&2I&0\\-\mathbf1^\top&0&0\end{pmatrix}.
\]
Indeed $A_0D_0+D_0A_0=\mathbf1\mathbf1^\top-I/2$, and $D_0v=\mathbf1$. The comparison corresponds to suppressing the inverse-$t$ blocks of $K$, with its last diagonal unchanged; that diagonal makes no contribution because the last block of $D$ vanishes. On the first-block orthogonal complement of $\mathbf1$, the eigenvalue is $1/2$ ($m-1$ copies); on the second block it is $2$ ($m$ copies). On the remaining two-dimensional space the matrix is $\begin{pmatrix}1/2-m&-\sqrt m\\-\sqrt m&0\end{pmatrix}$. Its characteristic polynomial $x^2+(m-1/2)x-m$ is negative at both $1/2$ and $-1/2$. Thus the comparison matrix has $2m$ positive and one negative eigenvalue, each of magnitude at least $1/2$.

The omitted part of $K$ has row norm at most $(3m+2)/t$, using $\|A_0+I\|_{\rm row}\le m+1$, $\|v\|_1\le m$, $t\ge1$. Consequently
\[
 \|KD+DK-M_\infty\|_2\le2h(3m+2)/t<1/16.
\]
Now $S(X_*)/s=-(KD+DK)-sD^2+sR^\top R$. Its difference from $-M_\infty$ has norm at most $1/16+1/256+2s<1/2$, since $sh^2=1/256$ and $\|R^\top R\|\le2$. The min--max eigenvalue perturbation bound \cite{horn} preserves the strict signs and gives the result.
\end{proof}
Together Lemmas~\ref{lem:exposure}--\ref{lem:test} give $k=m+1$, $q\le1$. Proposition~\ref{prop:upper} gives $q\ge1$ since $k>0$. The gap is $m$. A rational realization follows from \eqref{eq:real} with $X=K,E=sR$ (here the factor in that formula is distinct from the lower slack in \eqref{eq:core}). For even $p=2m+2$ append one exact channel with $A=L=B=C=1$; the zero width fixes its couplings, and its residual vanishes. Thus the upper bound is attained for every $p\ge3$; for $p=1,2$ the gap is always zero.

\section{The complete count lattice}\label{sec:lattice}
For any integer pair satisfying \eqref{eq:lattice}, if $k=q$ take $K=L=B=I_p$, $C=\diag(2I_q,I_{p-q})$. Otherwise write $m=k-q\ge1$. Then $q\ge1$ and $p\ge2m+q$. Use the odd core \eqref{eq:core} of dimension $2m+1$ and append $q-1$ unit channels with $C=2I$, and $p-(2m+q)$ unit channels with $C=I$. All other moments and endpoints on the appended blocks are identity. Their widths are zero, which implies that the cross entries of both positive semidefinite slacks vanish there. Hence the full band, not just a diagonal subset, has fixed appended coordinates. Counts are additive, giving $k=m+q$ and $q$ as required; the unique feasible midpoint is the padded $K$. All matrices are rational and admit a rational state realization at $K$ by stacking the factors from each block. This proves sufficiency except for the positive-width assertion. For qualitative existence, Appendix~\ref{sec:profile-stability} (Theorem~\ref{thm:profile-stability}) gives simultaneous preservation of $k=h_0$ and $q=h_p$ under sufficiently small rational outer widening, with a strictly feasible interior point. Appendix~\ref{sec:widen} additionally gives explicit conservative bounds.

\section{Width and fixed-null coupling}\label{sec:width-coupling}
Define the intrinsic parameters in whitened coordinates. Let $W=B-L$, $r=\rank W$, $\mathcal V=\operatorname{im}W$, $\mathcal N=\ker W$. Fix any feasible $K$. Every $X\in[L,B]$ has $D=X-K$ supported on $\mathcal V$: both PSD slacks are dominated by $W$ and annihilate $\mathcal N$. The compression $G_N=S(K)|_{\mathcal N}$ (restriction of the quadratic form) is independent of the choice of $K$, because $Xv=Kv$ on $\mathcal N$. Write $a=\rank G_N$, $\mathcal Z=\ker G_N$ within $\mathcal N$, $z=p-r-a$, $\mathcal P=\mathcal N\ominus\mathcal Z$. Since $S(K)\succeq0$, it annihilates $\mathcal Z$. The fixed-null coupling and its rank are
\[
 J=P_{\mathcal Z}K|_{\mathcal V},\qquad s=\rank J,\qquad j=r-s.
\]
Here $P_{\mathcal Z}$ is orthogonal projection onto $\mathcal Z$. The map $J$ is independent of the feasible anchor, since the columns of $K$ on $\mathcal N$ are fixed and $K$ is symmetric. In particular $0\le s\le\min(r,z)\le\min(r,p-r)$.

\begin{lemma}[Width reduction and shorted interval]\label{lem:width-reduction}
For every admitted $X$, put $u=n_+(S(X))$, $v=n_-(S(X))$, and $t_D=\rank(S(X)|_{\mathcal Z})$, where the last restriction is a linear map, not a quadratic compression. Then
\begin{equation}\label{eq:width-point}
 2k-u\le a+r+t_D,\quad t_D\le\min(u-a,v,z),\quad
 k-u\le\left\lfloor\frac{\rank(X-K)}2\right\rfloor.
\end{equation}
In particular $k-u\le\lfloor r/2\rfloor$ and
\begin{equation}\label{eq:width-budget}
 h_b\ge\max\{q,k-\lfloor r/2\rfloor,2k-a-r-b\}.
\end{equation}
\end{lemma}
\begin{proof}
For $w\in\mathcal Z$, $S(X)w=-DKw\in\mathcal V$. Eliminate the positive pivot on $\mathcal P$ to obtain a residual on $\mathcal Z\oplus\mathcal V$ of the form $\begin{pmatrix}0&M\\M^\top&H\end{pmatrix}$, where $\rank M=t_D$. Such a matrix contributes $t_D$ positive and $t_D$ negative eigenvalues plus the inertia of $H|_{\ker M}$ and $z-t_D$ zero eigenvalues. Indeed choose orthonormal coordinates making the nonzero block $M_1$ invertible; the pivot $\begin{pmatrix}0&M_1\\M_1^\top&H_{11}\end{pmatrix}$ has inertia $(t_D,t_D,0)$ and its inverse has zero lower-right block, leaving the compression on $\ker M$ after elimination. This proves the bound on $t_D$.

Let $\mathcal Z_0=\ker(S(X)|_{\mathcal Z})$ and $\mathcal T=\mathcal V\cap (P_{\mathcal V}K\mathcal Z_0)^\perp$. Both $K$ and $X$ belong to the restricted interval of changes supported on $\mathcal T$. For a PSD matrix $P$, define its short to $\mathcal T$ by the block $P_{11}-P_{12}P_{22}^\dagger P_{21}$ on $\mathcal T$ and zero elsewhere, using the orthogonal split $\mathcal T\oplus\mathcal T^\perp$. Here $\dagger$ is the Moore--Penrose inverse. The range condition on the cross block follows from $P\succeq0$. Eliminating the complementary block shows that the short is PSD, lies below $P$, and for any symmetric change $D'$ supported on $\mathcal T$, $P+D'\succeq0$ iff $\operatorname{short}_{\mathcal T}(P)+D'\succeq0$. Thus the exact restricted interval is
\[
 [K-\operatorname{short}_{\mathcal T}(K-L),\ K+\operatorname{short}_{\mathcal T}(B-K)].
\]
All its points annihilate $\mathcal Z_0$ in the residual and have fixed columns on $\mathcal Z_0$. On $\mathcal Z_0^\perp$ compress the moments, subtracting $J_cJ_c^\top$ from the compression of $C$, where $J_c$ is the fixed cross block of $K$ to the deleted coordinates. The resulting residual is exactly the residual compression, since the compressed square differs by $J_cJ_c^\top$. Every compressed interval point lifts uniquely with the deleted blocks fixed. The lower endpoint remains positive definite, and $K$ supplies feasibility. Hence this is a three-moment problem of dimension $p'=a+r+t_D$ with minimum feasible rank $k'\ge k$ and minimum positive count $q'\le u$. If $p'=0$ the counts are zero. Otherwise Proposition~\ref{prop:upper} gives $2k-u\le2k'-q'\le p'$. Substituting $t_D\le u-a$ gives the width bound; substituting $t_D\le v$ gives the budget bound. To get the last inequality in \eqref{eq:width-point}, restrict the original interval to changes supported on $\operatorname{im}(X-K)$ by the same shorting operation before applying the width bound. This subproblem contains $K,X$, its minimum feasible rank cannot decrease, and its width rank is at most $\rank(X-K)$. The argument concerns exact ranks, not numerical rank thresholds.
\end{proof}

\begin{proposition}[Exact active reduction and coupling bounds]\label{prop:coupling}
In orthonormal coordinates $\mathcal P,\mathcal Z,\mathcal V$ write
\[
 S(K)=\begin{pmatrix}G&0&R_c\\0&0&0\\R_c^\top&0&S_1\end{pmatrix},\quad
 K_{\mathcal P\mathcal V}=U_c,\quad K_{\mathcal Z\mathcal V}=J,\quad K_{\mathcal V\mathcal V}=M_c,
\]
with $G\succ0$ on $\mathcal P$. Put $E=(K-L)|_{\mathcal V}$, $F=(B-K)|_{\mathcal V}$ and, omitting empty-pivot terms,
\begin{align*}
 P_0&=S_1-R_c^\top G^{-1}R_c, & A_c&=M_c-R_c^\top G^{-1}U_c,\\
 H_0&=I+U_c^\top G^{-1}U_c, & H(D)&=P_0-A_cD-DA_c^\top-DH_0D.
\end{align*}
The active change is $-E\preceq D\preceq F$. With $t_D=\rank JD$ and $\mathcal W_D=\ker JD$ in $\mathcal V$, the entire budget problem reduces exactly to
\begin{equation}\label{eq:active-budget}
 h_b=a+\min_{\substack{-E\preceq D\preceq F\\t_D+n_-(H(D)|_{\mathcal W_D})\le b}}
 [t_D+n_+(H(D)|_{\mathcal W_D})].
\end{equation}
Feasibility requires $JD=0$ and $H(D)\succeq0$. In particular,
\begin{align}
 k-q&\le\min\{j,\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor\},\label{eq:coupling-gap}\\
 h_b&\ge k-\min\{j,\lfloor(j+\min(b,s))/2\rfloor,\lfloor r/2\rfloor\}.\label{eq:coupling-budget}
\end{align}
\end{proposition}
\begin{proof}
Expand $S(K+D)$. The $\mathcal P,\mathcal V$ block is $R_c-U_cD$ and the $\mathcal Z,\mathcal V$ block is $-JD$. Eliminating $G$ gives $\begin{pmatrix}0&-JD\\-DJ^\top&H(D)\end{pmatrix}$, so the paired-pivot argument of Lemma~\ref{lem:width-reduction} gives inertia counts $u=a+t_D+n_+(H(D)|_{\mathcal W_D})$, $v=t_D+n_-(H(D)|_{\mathcal W_D})$. This proves \eqref{eq:active-budget}, including singular cases. Feasible changes are supported on $\ker J$ and their exact interval is obtained by shorting $E,F$ to that space. No assertion that every such change is feasible is needed. Nor need $A_c$ be symmetric.

Set $d=\rank D$, $l=\rank P_0$. On $\ker D\subset\mathcal W_D$, the quadratic form of $H(D)$ equals that of $P_0$. Since $P_0\succeq0$, $u\ge a+t_D+\max(0,l-d)$. The feasible anchor has rank $a+l\ge k$, so $k-u\le d-t_D=\dim(\operatorname{im}D\cap\ker J)\le j$. Also $t_D\le\min(v,s)$, hence $d\le j+\min(v,s)$. Combining with Lemma~\ref{lem:width-reduction} and the universal dimension cap gives both inequalities. In particular $j=0$ implies all $h_b=k=q$; when $j\le1$ (or $r\le3$) the total gap is at most one. When $j=2$, \eqref{eq:coupling-budget} gives $h_0-h_1\le1$. These are not a general unit-drop theorem.
\end{proof}

\section{Sharp classification at fixed width and coupling ranks}\label{sec:coupling-sharpness}
\begin{theorem}[Coupling-resolved sharp gap]\label{thm:coupling-sharp}
Let $g(p,r,s)$ denote the maximum of $k-q$ over feasible bands in the whitened model having the specified width and fixed-null coupling ranks. For every admissible triple
\[
 p\ge1,\qquad 0\le r\le p,\qquad 0\le s\le\min(r,p-r),
\]
one has
\begin{equation}\label{eq:coupling-sharp}
 \boxed{g(p,r,s)=\min\{r-s,\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor\}.}
\end{equation}
All maxima are attained by rational data. Consequently the maximum at prescribed $p,r$ alone is
\begin{equation}\label{eq:width-sharp}
 g(p,r)=\min\{\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor\}.
\end{equation}
No additional restriction on $a=\rank G_N$ is imposed.
\end{theorem}
\begin{proof}
The upper bound is \eqref{eq:coupling-gap}. We construct matching witnesses, paying attention to coupled off-diagonal changes in each full Loewner interval.

\emph{Strong coupling $s\ge j$.} First take a core with $m=j\ge1$, fixed/active/active blocks of size $m$, and
\begin{gather*}
 K=\begin{pmatrix}4I&I&0\\I&4I&0\\0&0&4I\end{pmatrix},\qquad S_0=\diag(0,I,I),\\
 E_c=\tfrac12\begin{pmatrix}I&I\\I&I\end{pmatrix},\qquad F_c=\tfrac12\begin{pmatrix}I&-I\\-I&I\end{pmatrix},\\
 C=K^2+S_0,\quad L=K-\diag(0,E_c),\quad B=K+\diag(0,F_c).
\end{gather*}
Here $E_c,F_c$ are complementary projections, $K\succeq3I$ and $L\succeq2I$. The fixed residual vanishes and $J=[I,0]$. Feasibility restricts $D$ to the second active block. The two slack Schur complements are then $D_{22}$ and $-D_{22}$, so $D=0$ and $k=2m$. For any orthogonal projection $P_b$ of rank $w=\min(b,m)$, choose $D_b=\begin{pmatrix}0&-P_b\\-P_b&0\end{pmatrix}$. The lower and upper projections swap on the selected coordinates, so this is an admitted change. Its residual is
\[
 \begin{pmatrix}0&0&P_b\\0&I-P_b&8P_b\\P_b&8P_b&I-P_b\end{pmatrix},
\]
with inertia $(2m-w,w,m)$, by separating selected and unselected coordinates. Coordinate projections make the witness rational.

Append $\ell=s-j$ locked fixed/active pairs, each $K=\begin{pmatrix}4&1\\1&4\end{pmatrix}$, $C=K^2$, width only in the active coordinate with lower and upper slacks $1/2$. Append $p-r-s$ exactly fixed unit channels with zero residual. The resulting $p,r,s$ are as prescribed. All band changes may couple the active blocks, but feasible changes must be supported on $\ker J$, precisely the second core block. The preceding slack argument still forces $D=0$. For any admitted change let $t_1$ be the rank of its column restriction to the first core active block, so $t_1\le t_D$. If $v=(u,0)$ in that block lies in $\ker D$, let $P=E+D$, with $E$ the global lower slack. On the full active space $0\preceq P\preceq I$ and $Pv=Ev$. Since $E^2v=Ev$, $v^\top(P-P^2)v=0$, implying $PEv=Ev$ and $DEv=0$. As $Ev=(u,u)/2$ on the core, the matching second-block directions are also annihilated by $D$. Thus $\dim(\operatorname{im}D\cap\ker J)\le t_1$. The proof of Proposition~\ref{prop:coupling} gives $k-u\le t_1\le v_-$, where $v_-=n_-(S(X))$. Together with the explicit witnesses, $h_b=2m-\min(b,m)$ and $q=m$. For $j=0$ use only the locked pairs and fixed channels, giving gap zero. This attains the cap $j$ throughout the strong-coupling regime.

\emph{A weak-coupling core.} For any integer $n\ge1$, use the matrices $K,L,B,X_*$ of \eqref{eq:core} with $m=n$, writing $\varepsilon$ for its small scalar. Modify only $C$ by replacing the anchor residual with
\begin{equation}\label{eq:weak-residual}
 S_0'=\varepsilon^2\left(R_0^\top R_0+\frac{Q_nQ_n^\top}{1+t^2}\right),\qquad
 R_0=[-I,I/t,0],\quad Q_n=Qe_n.
\end{equation}
The two summands are orthogonal, $\rank S_0'=n+1$, $\|S_0'\|_2\le2\varepsilon^2$. The fixed last residual is now zero, and $J=[v^\top,-v^\top/t]$ has rank one. Let $W_e=\sum_{i<n}Q_iQ_i^\top$, possibly zero. Then $W_eS_0'=0$ and $KW_e+W_eK$ has diagonal $-2$ and $2t^2$ on the corresponding first and second coordinates, zero elsewhere. For feasible $Y=K+D$, expand the trace as in \eqref{eq:exposure}. It is nonpositive, since
\[
 \tr((KW_e+W_eK)D)=2\sum_{i<n}(B-Y)_{ii}
       +2t^2\sum_{i<n}(Y-L)_{n+i,n+i}\ge0.
\]
Feasibility forces all these slack diagonals, hence the exposed rows and columns of $D$, to vanish. Width support kills the last coordinate. Thus $D$ is supported only on the last first/second pair, including $n=1$. Feasibility further imposes $JD=0$, so by symmetry that pair block is $\alpha(1,t)^\top(1,t)$. Its second diagonal in the lower slack and first diagonal in the upper slack require $\alpha t^2\ge0$ and $-\alpha\ge0$, hence $D=0$. Therefore $K$ is unique feasible and $k=n+1$. The comparison of $KD+DK$ with $M_\infty$ in Lemma~\ref{lem:test} is unchanged for the original test $X_*$. Replacing the residual changes only the perturbation term, whose norm is still bounded by $2\varepsilon$ after division by $\varepsilon$. The inertia remains $(1,2n,0)$, and the zero-floor implication excludes $q=0$. The core realizes $(p,r,s)=(2n+1,2n,1)$ and gap $n$. No full budget profile for this modified core is asserted.

\emph{All remaining weak coupling.} Suppose $1\le s<j$, put $m=\lfloor r/2\rfloor$ and $n=m-s+1\ge1$. Combine one modified core of size $2n+1$ with $s-1$ copies of the strong core of size three. If $r$ is odd append a one-sided active scalar $K=C=L=1$, $B=2$. Append $p-r-s$ fixed unit channels. These local bands all have unique feasible anchors and disjoint ranges of the lower and upper anchor slacks. To see why the combination is exact despite coupling, any global feasible $Y$ satisfies $C_i-Y_{ii}^2=(C-Y^2)_{ii}+\sum_{h\ne i}Y_{ih}Y_{hi}\succeq0$, so each diagonal block equals its unique local anchor. The PSD global lower and upper slacks then force every off-diagonal block's columns into both local slack ranges; their intersection is zero. Thus the unique global feasible anchor is the direct sum, and its residual rank is $k=m+s$. Width and coupling ranks add. The block-diagonal test from the local witnesses has $s$ positive and $2m-s+1$ negative eigenvalues; hence $q\le s$, and \eqref{eq:coupling-gap} gives $q\ge s$. This achieves $m$, the cap for $s<j$ with $s\ge1$.

\emph{Zero coupling.} Let $m=\min(\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor)$. When $m=0$, use $K=C=I$ and $L=I-\Pi/4,B=I+\Pi/4$ with a coordinate projector $\Pi$ of rank $r$. Otherwise use the unmodified odd core with parameter $m$, padded to $p$ by fixed unit zero-residual channels. Its width rank is $2m$ and its gap is $m$. Choose a coordinate projector $\Pi$ containing the original width support and of rank exactly $r$. Replace $L,B$ by $L-\delta\Pi,B+\delta\Pi$. The new band lies between the old and the fully widened band. Theorem~\ref{thm:profile-stability} preserves $k,q$ (indeed every $h_b$) for sufficiently small positive rational $\delta$, by monotonicity under inclusion. The new width has rank $r$; its fixed null residual directions consist only of uncoupled fixed padding. If the old last coordinate remains fixed, its residual is positive and it is not in that null space. Thus $s=0$ remains exact. This attains the cap for zero coupling. All cases use rational data and strictly positive lower endpoints; maximizing over $s$ yields \eqref{eq:width-sharp}.
\end{proof}
\paragraph{Scope of the refined classification.}
Width rank is invariant under whitening; coupling rank is invariant under orthogonal changes in whitened coordinates. Full width forces $s=0$. The result does not fix $a$, classify intermediate profiles, or provide an efficient solver. The unit-step property is disproved in Appendix~\ref{sec:nonunit}. Priority for the problem-specific classification remains open.

\section{Interpretation and reproducibility}
The distinction is between a full-interval certificate and an exact feasible-dominated certificate. For example, in $p=7$ channels the construction has $r_{\rm ad}=8$ and $n_{\min}=11$, and no full-interval finite family of test spaces can certify more than eight dimensions. In contrast the feasible-dominated domain recovers eleven. The gap is not a lower bound on the failure of every possible inference method. It is a sharp limitation of the specified certificate with its full-interval quantifier. The following table gives the extremal counts for small dimensions (the zero-gap examples for $p=1,2$ use $k=q=0$).
\begin{center}
\begin{tabular}{rrrrr}\toprule
$p$&$k$&$q$&$n_{\min}$&$r_{\rm ad}$\\\midrule
1&0&0&1&1\\2&0&0&2&2\\3&2&1&5&4\\4&2&1&6&5\\5&3&1&8&6\\6&3&1&9&7\\7&4&1&11&8\\8&4&1&12&9\\9&5&1&14&10\\\bottomrule
\end{tabular}
\end{center}
The explicit width threshold is conservative and deteriorates with dimension; no well-conditioned construction, efficient outer search, maximal perturbation radius, or bit-complexity optimum is claimed. No additional moments, correlated uncertainty sets, spectral caps, native physical model, or bridge to a specific continuum theory are certified by these results.

\paragraph{Proof and code status.} The mathematical statements and proofs of the author-reviewed candidate are retained. A separate reproducibility package records exact rational finite checks and internal review of the central arguments. Finite checks are not formal proofs or external review. Priority remains open, as do $J(7)$ and the general budget profile classification. The rank-minimal band reduction preserves selected optima, not necessarily other budgets or coupling rank. No general efficient solver is claimed. This standalone manuscript does not revise the unrecovered canonical paper.

\paragraph{Author disclosures.} This work is primarily AI-generated, including substantial AI assistance in mathematical derivation, writing, and computational checks. The author reviewed v1.0.0-RC1, reports understanding some of the proofs, and considers its claims reasonably correct. The author reports no funding and no competing interests. This article is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. No external referee report, priority clearance, formal certification or submission is claimed.

\clearpage
\appendix
\section{Explicit strictly feasible positive-width bands}\label{sec:widen}
We give a quantitative version of the construction for every allowed pair. All norms without subscript are spectral norms. Widen the endpoints to $L_\delta=L-\delta I$, $B_\delta=B+\delta I$ while keeping $C$ fixed. If $k=q$, use the diagonal construction above and $0<\delta\le1/8$. Every test satisfies $\|X-I\|\le\delta$ and $\|X^2-I\|\le2\delta+\delta^2<1$, so it retains at least $q$ positive residual directions. The midpoint $K$ still has residual rank $q$, and $K-\delta I/2$ lies strictly inside the band with positive residual. This covers $q=0$ as well.

For $m=k-q\ge1$, use the padded construction of Section~\ref{sec:lattice}. Subscript $c$ denotes the unpadded core of dimension $c=2m+1$. Extend $E,F,W,H$ by zero and $K$ by identity, and let $S_0=C-K^2$ now include the positive and zero padded residuals. All identities of the exposure proof still hold. Write $N_0=\|K\|_{\rm row}$, and set
\begin{gather}
 M_0=2sh+2,\qquad A_1=m(1+t^2)+2,\qquad \eta(N)=\frac{s^2}{4(N+1)},\nonumber\\
 d(p,N)=\min\left\{\frac\tau2,1,\frac{\eta(N)}{2p},\frac{\eta(N)^2}{4p^2 M_0 A_1}\right\}.\label{eq:threshold1}
\end{gather}
\begin{lemma}[Feasible rank preservation]\label{lem:widthrank}
For $0<\delta\le d(p,N_0)$ the widened band has strictly positive lower endpoint, strictly positive width, a strictly feasible interior point, and the same minimum feasible residual rank $k$.
\end{lemma}
\begin{proof}
The point $K-\delta I/2$ has strictly positive slacks and residual $S_0+\delta K-\delta^2I/4\succ0$, using $K\succ\tau I$. The lower endpoint is positive by $L\succ\tau I$, and the width is at least $2\delta I$.

For feasible $Y$ let $M=Y-K$, $P=M+E+\delta I$, $N=B+\delta I-Y$. Both slacks are positive semidefinite and $P+N=E+F+2\delta I\preceq M_0 I$. Equation~\eqref{eq:exposure} still implies $\tr(HM)\le0$. The trace identity is now
\[
 \tr(HM)=2\tr N_{--}+2t^2\tr P_{++}-2m\delta(1+t^2).
\]
Hence the distinguished diagonal entries of $N_{--}$ and $P_{++}$ are at most $m\delta(1+t^2)$ (use $t\ge1$). In the remaining null block of $H$ both slack diagonals are at most $2\delta$. Thus these distinguished entries are at most $A_1\delta$ and every slack diagonal is at most $M_0$. Within the first block express $M$ via $N$, elsewhere via $P$ (the corresponding entries of $F$ or $E$ vanish). At least one index is distinguished in the selected slack. The positive-semidefinite $2\times2$ minor bound gives $|M_{ij}|\le\sqrt{M_0A_1\delta}+\delta$. Therefore
\[
 \|M\|\le p(\sqrt{M_0A_1\delta}+\delta)\le\eta(N_0),\qquad
 \|Y^2-K^2\|\le(2N_0+\eta(N_0))\eta(N_0)<s^2.
\]
On the $k$-dimensional positive support of $S_0$ the eigenvalues are at least $s^2$, including the appended positive eigenvalues $1$. Thus the compression of $S(Y)$ to this support is positive, forcing rank at least $k$. The retained feasible $K$ attains that rank.
\end{proof}
\begin{theorem}[Quantitative full lattice]\label{thm:width}
Let $d_c=d(c,\|K_c\|_{\rm row})$, $\epsilon=\tau d_c/2$, and $b=\epsilon/[4(N_0+2)]$. Define
\begin{equation}\label{eq:threshold2}
 \delta_{\rm all}=\min\left\{d(p,N_0),\frac{d_c}{2},\frac{b}{2p},\frac{b^2}{8p^2M_0}\right\}>0.
\end{equation}
For any $0<\delta\le\delta_{\rm all}$ both $k$ and $q$ are preserved in the widened band. In particular a rational positive $\delta$ produces a rational strictly feasible band attaining the prescribed pair.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:widthrank} preserves $k$. First consider any core test $Z\in[L_c-\delta I,B_c+\delta I]$, so $Z\succeq\tau I/2$. Suppose $C_c-Z^2\preceq\epsilon I$. With $u=d_c/2$, $2uZ\succeq\epsilon I$, and $C_c\preceq(Z+uI)^2$. Positive square-root monotonicity implies
\[
 K_c\preceq C_c^{1/2}\preceq Z+uI\preceq B_c+d_c I.
\]
The first inequality uses $K_c^2\preceq C_c$. Thus $C_c^{1/2}$ lies in the $d_c$-widened core band, contradicting Lemma~\ref{lem:widthrank} since this midpoint has zero residual. It follows that $\lambda_{\max}(C_c-Z^2)>\epsilon$ uniformly over core tests.

For an arbitrary full-band test $X$, set $X_0=\diag(X_{cc},I_{\rm pad})$. The padded diagonal block of $X$ differs from identity by norm at most $\delta$. Its cross entries are at most $\sqrt{2\delta M_0}$ in absolute value, by the positive-semidefinite lower slack whose padded diagonal is at most $2\delta$ and core diagonal at most $M_0$. Hence $\|X-X_0\|\le p(\sqrt{2\delta M_0}+\delta)\le b$. Without padding this norm is zero. Also $\|X_0\|\le N_0+2$ by the endpoint shifts, so
\[
 \|X^2-X_0^2\|\le(2(N_0+2)+b)b<\epsilon.
\]
The block-diagonal residual $C-X_0^2$ has a core direction of eigenvalue greater than $\epsilon$, together with $q-1$ padded positive directions of eigenvalue $1>\epsilon$. On their combined $q$-space the residual of $X$ remains positive by the perturbation bound. Thus every test has positive count at least $q$. The retained $X_*$ (with its identity padding) has exactly $q$ positives. Both counts are therefore unchanged, completing Theorem~\ref{thm:classification}.
\end{proof}

\section{Exact affine-slice lift and comparison of domains}\label{app:lift}
The one-sided constraint and single-congruence objective in Tian's 2013 Theorems~3.3--3.4 \cite{tianlmi} do not directly give the joint extrema in \eqref{eq:kq}. The related 2013 fixed-rank preprint \cite{tianpre} and the 2015 survey \cite{tiansurvey} treat rank and sign restrictions on a Hermitian variable. The following elementary lift makes the missing coupling explicit rather than asserting that all reductions are impossible.

Write $W=B-L=H M H^\top$ with $H$ injective, $M\succ0$, and $r=\rank W>0$. The zero-width case is a singleton. Every point in the band is uniquely written as
\[
 X=L+H U H^\top,\qquad U,V\succeq0,\quad U+V=M.
\]
Indeed, the positive semidefinite matrices $X-L$ and $B-X$ are dominated by $W$, so they vanish on $\ker W$ and their ranges lie in $\operatorname{ran}H$. Applying the left inverse $(H^\top H)^{-1}H^\top$ on both sides gives the two slacks and their sum; the converse follows by substitution. Rational data admit rational $H,M$ by choosing an independent column basis of $W$. Set $F_\pm=\binom{H}{\pm H}$, $J=[F_+,F_-]$, and $Z=\diag(U,V)$. Then
\begin{equation}\label{eq:s48lift}
 G(X)=G_0+\tfrac12 JZJ^\top,\quad
 G_0=G(L)-\tfrac12 F_- M F_-^\top.
\end{equation}
Thus $p+q$ minimizes positive inertia on this affine slice of the PSD cone, while $p+k$ minimizes rank on the same slice with the additional constraint $G\succeq0$. The original off-diagonal update has both signs: $G(B)-G(L)$ is orthogonally similar to $\diag(W,-W)$, so it cannot be a fixed signed congruence of $W$ when $r>0$. Nevertheless \eqref{eq:s48lift} is a single-congruence lift, subject to the essential coupled equality and block structure. This does not claim a new general lifting method.

For a rational scalar example take $L=1,B=2,C=441/100$. All original $G(x)$ are positive definite, so both minima are two. With $H=M=1$ the lifted base matrix is
\[
 G_0=\begin{pmatrix}1/2&3/2\\3/2&391/100\end{pmatrix}.
\]
If the equality $U+V=1$ is dropped, $U=0,V=59/741$ is PSD and gives a rank-one PSD Gram matrix: its determinant is $(-59+741V)/200=0$ and its first diagonal entry is positive. The positive eigenvalue of $G_0$ cannot disappear under PSD updates, so both relaxed minima are one, even if the lifted variable is required to have rank one. Conversely, retaining the sum equality but dropping PSD of the slacks permits $U=11/10,V=-1/10$, giving the rank-one PSD Gram at $x=21/10$ outside the band. The first diagonal entry is fixed at one, so both minima are again one. Neither relaxation is exact. Related equality-constrained problems are treated in \cite{tianeq,tian2016}, but this example requires keeping both the cone and the coupled affine slice. We have not established non-reducibility to all published optimization results. Priority for the joint classification remains open.

\section{A two-budget semidefinite formulation}\label{sec:budget}
The problem does fit the established broad class of affine PSD rank minimization, as formulated in Vandenberghe and Boyd \cite[Section~7.3]{vandenberghe}, and studied in system theory \cite{fazelsystem}. A useful way to make the connection precise is to permit a positive semidefinite increment $Y$ to the final moment. Define
\[
 P(X,Y)=\begin{pmatrix}I&X\\X&C+Y\end{pmatrix},\qquad M=\|B\|_\infty^2,
\]
where the norm is the maximum absolute row sum. For integers $a,b\in[0,p]$, the following exact equivalence holds for each $X\in\mathcal I$:
\begin{align*}
 &\exists\,0\preceq Y\preceq MI:\quad P(X,Y)\succeq0,\quad
 \rank P(X,Y)\le p+a,\quad\rank Y\le b\\
 &\hspace{22mm}\Longleftrightarrow\quad n_+(S(X))\le a,\quad n_-(S(X))\le b.
\end{align*}
Indeed, the Schur complement gives $S+Y\succeq0$ and $\rank P=p+\rank(S+Y)$. Since $S\preceq S+Y$ and $-S\preceq Y$, the inertia bounds are necessary. Conversely choose $Y=S_-$, the spectral negative part of $S$, so $S+Y=S_+$. Both rank bounds are attained simultaneously. The feasible-band assumption gives $C\succeq0$ and $-S=X^2-C\preceq MI$; hence $S_-\preceq MI$. This uses only classical spectral decomposition, not a new general rank-minimization principle.

The compact lifted set defines an integer hierarchy
\begin{equation}\label{eq:budget}
 h_b=\min_{\substack{X\in\mathcal I,\,0\preceq Y\preceq MI\\P(X,Y)\succeq0,\,\rank Y\le b}}(\rank P(X,Y)-p)
 =\min_{\substack{X\in\mathcal I\\n_-(S(X))\le b}}n_+(S(X)).
\end{equation}
It is nonincreasing, with $h_0=k$, $h_p=q$. The objective is the rank of a designated affine PSD block, not the rank of the full block-diagonal constraint pencil. In physical terms the nonzero slack changes $C$: it is not a realization of the original three moments.

For rational input, a finite algebraic decision formulation for each pair of budgets is
\[
 X-L=UU^\top,\qquad B-X=VV^\top,\qquad C-X^2=EE^\top-FF^\top,
\]
where $X$ is symmetric, $U,V$ are $p$ by $p$, and $E,F$ have $a,b$ columns, respectively. Zero columns means the zero product. These real quadratic equations are equivalent to the budgets by the same inertia inequalities and spectral factorization. In original rational coordinates replace $X^2$ by $XA^{-1}X$. General real algebraic decision and sampling algorithms \cite{basu} therefore give exact decisions and real algebraic witnesses in principle, without a genericity hypothesis on the pencil. At most $p+1$ decisions in increasing $a$ suffice for each $b$. We have not implemented such a global solver or established an efficient complexity bound. Rational input does not imply rational witnesses: $p=1,L=1,B=2,C=2$ has $h_0=0$ only at $X=\sqrt{2}$.

For $q\le r<k$, interpolate from a feasible rank-$k$ midpoint to a full-band minimizer of positive inertia. At the first point with positive count at most $r$, the $(r+1)$th largest eigenvalue of $S$ equals zero by continuity. Thus the negative count is at most $p-r-1$. It follows that $h_{p-r-1}\le r$ and
\[
 h_b\le \min\{k,\max(q,p-b-1)\},\qquad 0\le b\le p.
\]
In particular a strict gap closes at budget $p-q-1$ or earlier.

\begin{proposition}[An exact rank-budget staircase]\label{prop:staircase}
For $p=3m$, $m\ge1$, use the rational blocks of size $m$, with $I=I_m$,
\begin{gather*}
 K=\begin{pmatrix}3I&I&0\\I&3I&0\\0&0&3I\end{pmatrix},\quad
 U=\begin{pmatrix}0\\I\\I\end{pmatrix},\quad V=\begin{pmatrix}0\\I\\-I\end{pmatrix},\\
 L=K-UU^\top,\quad B=K+VV^\top,\quad C=K^2+\diag(0,I,I).
\end{gather*}
Then $h_b=2m-\min(b,m)$ for $0\le b\le 3m$, even allowing all cross-channel couplings in the interval.
\end{proposition}
\begin{proof}
The lower endpoint is positive by its scalar leading minors $3,5,7$. The midpoint $K$ is feasible. Since $B-L=\diag(0,2I,2I)$, any admissible $X$ has $X=K+\diag(0,D)$ with $D$ symmetric on the lower two blocks. Write $J=[D_{11},D_{12}]$ and $t=\rank J$. For $u\in N=\ker J^\top$, $D(u,0)=0$. Testing the two endpoint inequalities on $(u,-u)$ and $(u,u)$ yields $u^\top D_{22}u=0$. The lower PSD slack annihilates $(u,-u)$; its rank-update term does so separately, giving $D(0,u)=0$. Thus $D$ annihilates $N\times N$. The residual has form $\begin{pmatrix}0&-J\\-J^\top&H\end{pmatrix}$. Splitting the paired rank-$t$ block gives $t$ positive and $t$ negative eigenvalues plus the inertia of $H$ on $\ker J$ (the inverse paired block has zero lower-right block). The residual is positive identity on the $2(m-t)$ dimensional subspace $N\times N\subset\ker J$. Hence $n_+\ge2m-t$ and $n_-\ge t$, giving $h_b\ge\max(m,2m-b)$.

For the upper witness let $X_0$ have scalar blocks $\begin{pmatrix}3&1&0\\1&2&-1\\0&-1&4\end{pmatrix}$ repeated across channels, and use the scalar path $K+z(X_0-K)$ for $0\le z\le1$. Both endpoints lie in the band by the PSD slacks. In scalar blocks its residual is
\[
 \begin{pmatrix}0&z&z\\ z&1+6z-2z^2&6z\\ z&6z&1-6z-2z^2\end{pmatrix}.
\]
The determinant is $2z^2(2z^2+6z-1)$ and the leading two-by-two minor is $-z^2$. At $z_*=(-3+\sqrt{11})/2\in(1/7,1/6)$ the inertia is $(1,1,1)$. Use $\min(b,m)$ scalar blocks at $z_*$ and the others at $K$, whose scalar residual has inertia $(2,0,1)$. The block-diagonal choice belongs to the full coupled band after permutation, and attains the claimed bound by \eqref{eq:budget}.
\end{proof}
This is a specific hierarchy profile, not a classification of every possible profile. Section~\ref{sec:profile-stability} extends the entire profile to positive widths. The example also illustrates why algebraic rather than only rational witnesses can be useful.

Henrion, Naldi and Safey El Din \cite[Theorem~3]{henrionlmi} and Naldi \cite[Theorem~8]{naldi} develop exact algorithms under stated genericity hypotheses. Those hypotheses and the designated-rank objective require attention before application to these structured pencils. For instance $L=1,B=3,C=4$ in one channel gives feasible $x\in[1,2]$. The whole constraint pencil $\diag(x-L,B-x,G(x))$ has equal minimum rank three at both endpoints, whereas $G(1)$ has rank two and $G(2)$ rank one. A minimum-total-rank solution need not minimize the required block. In the distinct case $L=1,B=2,C=1$, that four-by-four pencil has rank two at $x=1$, though the generic complex rank-at-most-two locus in one variable has negative expected dimension. The generic dimension condition fails for this pencil. These examples do not exclude other reductions to existing exact algorithms. Neither general NP-hardness of rank minimization nor generic polynomial complexity for fixed matrix size establishes the complexity of this particular structured problem. Our contribution candidates remain the joint classification, order-repair result and specific hierarchy bounds rather than the general optimization class. The stability result below uses classical compactness and spectral perturbation; its quantitative coupled-family application is a candidate contribution, not a priority claim about eigenvalue continuity.

\section{Simultaneous stability of the rank-budget profile}\label{sec:profile-stability}
Here $C$ remains fixed, and the widening is performed in whitened coordinates. For $\delta\ge0$ put $\mathcal I_\delta=[L-\delta I,B+\delta I]$ and define $h_b(\delta)$ by the inertia expression in \eqref{eq:budget}, with $\mathcal I$ replaced by $\mathcal I_\delta$. Only widths with $L-\delta I\succ0$ are considered. Write $\lambda_j$ for eigenvalues in descending order, and use the spectral norm except where the maximum absolute row-sum norm $\|\cdot\|_\infty$ is indicated.

\begin{theorem}[Simultaneous stability under outer widening]\label{thm:profile-stability}
For every feasible fixed-endpoint band there is a $\delta_0>0$ such that for every $0<\delta\le\delta_0$ the widened band has positive definite width, a strictly feasible interior midpoint, and
\[
 h_b(\delta)=h_b(0),\qquad b=0,\ldots,p.
\]
More precisely, write $W=(B-L)/2$ and let $h=h_b(0)>0$. Define on $\mathcal I$ the functions
\[
 f_b(X)=\begin{cases}
 \max\{\lambda_h(S(X)),-\lambda_{p-b}(S(X))\},&b<p,\\
 \lambda_h(S(X)),&b=p.
 \end{cases}
\]
If some $h_b(0)>0$, then $\mu=\min_{b:h_b(0)>0}\min_{X\in\mathcal I}f_b(X)>0$. A sufficient threshold is
\begin{equation}\label{eq:profile-threshold}
 \delta_0=\min\left\{1,\frac{\lambda_{\min}(L)}2,
 \left(\frac{\mu}{2\Gamma}\right)^2\right\},\qquad
 \Gamma=2(2\|B\|_\infty+1)(\|W\|_\infty+1).
\end{equation}
If all $h_b(0)=0$, the last term in the minimum is unnecessary.
\end{theorem}
\begin{proof}
The caps $n_+(S)\le a$ and $n_-(S)\le b$ are closed eigenvalue inequalities. If, for some budget $b$, arbitrarily small outer widenings admitted a smaller positive count, a sequence of such witnesses with widths tending to zero would be uniformly bounded. A convergent subsequence would give a point in the original band obeying $n_+\le h_b(0)-1$ and $n_-\le b$, which contradicts the definition of $h_b(0)$. There are finitely many budgets; the original witnesses remain admitted. This proves simultaneous preservation. For any feasible $K$, the point $K-\delta I/2$ lies strictly inside the widened band, with residual $S(K)+\delta K-\delta^2 I/4\succ0$ for sufficiently small $\delta>0$.

For the quantitative assertion, $f_b$ is continuous and strictly positive on the original compact band: $f_b\le0$ would imply both forbidden caps, or only the positive cap when $b=p$. Thus $\mu>0$. Let $N=(B+L)/2$. Any $Y\in\mathcal I_\delta$ can be written as $Y=N+(W+\delta I)^{1/2}T(W+\delta I)^{1/2}$ with a symmetric contraction $T$. Then $X=N+W^{1/2}TW^{1/2}$ is in the original band. The two square roots commute, and their difference has norm at most $\sqrt\delta$. For $\delta\le1$ this gives
\[
 \|Y-X\|\le 2\sqrt\delta\sqrt{\|W\|+1}.
\]
With $L-\delta I\succ0$, the bounds $\|Y\|\le\|B\|+1$, $\|X\|\le\|B\|$ give $\|S(Y)-S(X)\|\le\Gamma\sqrt\delta$. Ordered eigenvalues are Lipschitz with constant one in this norm, so $f_b(Y)\ge\mu-\Gamma\sqrt\delta\ge\mu/2$ under \eqref{eq:profile-threshold}. The two forbidden caps cannot occur. Strict feasibility of $K-\delta I/2$ follows from $K\succeq L$ and $\delta\le\lambda_{\min}(L)/2$. If the profile is zero, monotonicity under widening gives preservation directly.
\end{proof}
The threshold uses an unknown continuum margin $\mu$, not an efficient algorithm for computing it. When the data are rational and the profile is known, real-algebraic decision methods can in principle certify a positive rational lower bound for $\mu$. The theorem shows that every attainable full profile also occurs with positive definite width and strict interior feasibility; it does not characterize all attainable profiles. In the next result we give a rational, explicitly computable threshold for the staircase in Proposition~\ref{prop:staircase}.

\begin{proposition}[Explicit full-width staircase]\label{prop:wide-staircase}
For the $p=3m$ band of Proposition~\ref{prop:staircase}, set
\[
 a_0=1,\qquad a_{i+1}=a_i^4/2^{30},\qquad
 \mu_m=a_m^2/140,\qquad
 \delta_m=\min\{1/4,(\mu_m/78)^2\}.
\]
For every $0<\delta\le\delta_m$, the widened band has positive definite width and a strictly feasible interior midpoint, and $h_b(\delta)=2m-\min(b,m)$ for all $0\le b\le3m$.
\end{proposition}
\begin{proof}
In the original band $L\succ I/2$ (the leading scalar minors of $L-I/2$ are $5/2,11/4,13/8$), $B\preceq6I$, and $\|K\|=4$. Write $X=K+\diag(0,D)$ with $D$ on the two tail blocks, $D_c=\begin{pmatrix}0&-I\\-I&0\end{pmatrix}$. Then $\|D-D_c\|\le1$, $\|D\|\le2$. With $J=[D_{11},D_{12}]$, $H=I_{2m}-6D-D^2$, we have $S(X)=\begin{pmatrix}0&-J\\-J^\top&H\end{pmatrix}$ and $\|H\|\le17$.

Among the $m+1$ disjoint half-open intervals $(a_{i+1},a_i]$, $0\le i\le m$, at least one contains none of the $m$ singular values of $J$. Fix such an $i$, let $t$ count values exceeding $a_i$, and put $\varepsilon=a_{i+1}$. The left singular space $N_0$ corresponding to values at most $\varepsilon$ has dimension $m-t$. For $u\in N_0$, $\|D(u,0)\|=\|J^\top u\|\le\varepsilon\|u\|$. Write $a=u^\top D_{11}u$, $c=u^\top D_{12}u$, $d=u^\top D_{22}u$. Testing the lower and upper slacks on $(u,-u)$ and $(u,u)$ gives $a-2c+d\ge0$ and $a+2c+d\le0$, so $|d|\le3\varepsilon\|u\|^2$. The lower slack $P=D+\begin{pmatrix}I&I\\I&I\end{pmatrix}$ satisfies $0\preceq P\preceq2I$ and has quadratic form at most $6\varepsilon\|u\|^2$ on $(u,-u)$. Hence $\|D(u,-u)\|=\|P(u,-u)\|\le\sqrt{12\varepsilon}\|u\|$ and $\|D(0,u)\|\le5\sqrt\varepsilon\|u\|$.

Let $P_0$ be the projector onto $N_0$ in each of the two tail blocks. Then $\|DP_0\|\le6\sqrt\varepsilon$ and $D'=(I-P_0)D(I-P_0)$ satisfies $\|D-D'\|\le12\sqrt\varepsilon$. It lies in the original tail interval: the fixed endpoint updates commute with the repeated projectors, and each slack of $D'$ is the compression of the original slack on the high subspace plus the slack of zero on its orthogonal complement. Put $X'=K+\diag(0,D')$. By singular value perturbation, $J'=[D'_{11},D'_{12}]$ has exactly $t$ nonzero singular values, each greater than $a_i/2$ (the rank is at most $t$ because its low left space is killed). On the high left and corresponding right singular spaces, the paired compression of $S(X')$ is $\begin{pmatrix}0&-J_r\\-J_r^\top&H_r\end{pmatrix}$. It has inertia $(t,t,0)$, and its inverse has blocks $-J_r^{-\top}H_rJ_r^{-1}$, $-J_r^{-\top}$, $-J_r^{-1}$, and $0$. Its norm is at most $68/a_i^2+2/a_i\le70/a_i^2$. Thus the paired compression has $t$ eigenvalues at least $a_i^2/70$ and $t$ at most $-a_i^2/70$. In addition, the two low tail blocks give $2(m-t)$ positive unit eigenvalues, with no coupling to the paired compression. The same conclusion is immediate for $t=0$. By the variational principle, $S(X')$ has at least $2m-t$ eigenvalues at least $a_i^2/70$ and at least $t$ at most $-a_i^2/70$.

Since $\|X\|,\|X'\|\le6$, the residual change is at most $144\sqrt\varepsilon=144 a_i^2/32768<a_i^2/140$. Therefore for every original $X$, there is some $t\in\{0,\ldots,m\}$ for which $S(X)$ has at least $2m-t$ eigenvalues at least $\mu_m$ and $t$ eigenvalues at most $-\mu_m$.

Finally the original half-width is $\diag(0,I,I)$. For $Y\in\mathcal I_\delta$, its displacement from the common center has top block of norm at most $\delta$, top-to-tail block of norm at most $\sqrt{\delta(1+\delta)}$, and tail block of norm at most $1+\delta$. Zero the top and off-diagonal blocks of this displacement and divide the tail block by $1+\delta$ to obtain an original-band point $X$. The block-diagonal part of the difference has norm at most $\delta$, and hence $\|Y-X\|\le\delta+\sqrt{\delta(1+\delta)}\le3\sqrt\delta$. The residual change is at most $39\sqrt\delta\le\mu_m/2$ since $\|Y\|\le7$, $\|X\|\le6$. The two sign counts therefore survive. If $n_-(S(Y))\le b$, the corresponding $t$ is at most $b$ and $m$, so $n_+(S(Y))\ge2m-\min(b,m)$. All upper witnesses of Proposition~\ref{prop:staircase} remain in the widened band. The point $K-\delta I/2$ is strictly within the widened interval; its residual is $S(K)+\delta K-\delta^2 I/4\succ0$ because $K\succeq L\succ I/2$ and $\delta\le1/4$. 
\end{proof}
The proof does not bound every nonzero eigenvalue away from zero. It uses simultaneous lower bounds for two sign counts with a sample-dependent $t$. The sufficient radius decays rapidly with $m$; neither an optimal radius nor practical numerical conditioning is claimed.

\section{Exact staircases for the extremal family}\label{sec:extremal-profile}
The odd core of Section~\ref{sec:core} has $k=m+1$ and $q=1$. We now determine its intermediate correction budgets, including arbitrary coupled changes. In this section write $\varepsilon$ for the small scalar $s$ in \eqref{eq:core}, to reserve $s$ for a coupling rank below.
\begin{theorem}[Extremal staircase and realization of linear profiles]\label{thm:extremal-profile}
For the odd core \eqref{eq:core}, and its even extension by one exact unit channel,
\[
 h_b=m+1-\min(b,m),\qquad 0\le b\le p.
\]
Moreover, for every admissible pair $(k,q)$ in \eqref{eq:lattice}, there is a rational band realizing $h_b=\max(q,k-b)$ simultaneously for all budgets. Such a profile is also attained with positive-definite width and strict feasibility. This is an existence assertion for one shape, not a universal constraint on all profiles.
\end{theorem}
\begin{proof}
Write $X=K+D$ in the odd core. The last coordinate of $D$ is zero, by the width support. In the first two blocks, $-D_{11},D_{22}\succeq0$. Put $J_*= -D_{11}+t^2D_{22}$, $\ell=\rank J_*$, and $\mathcal N=\ker J_*$. Both diagonal blocks annihilate $\mathcal N$; the upper and lower positive semidefinite slacks then force both off-diagonal blocks to annihilate it as well. Thus $D$ kills $\mathcal N\oplus\mathcal N$ and the last coordinate. On this space the compression of $S(X)$ equals that of $S_0$ and has $m-\ell+1$ positive eigenvalues. Also $S_0Q=0$ and \eqref{eq:expose} imply
\[
 Q^\top S(X)Q=-2J_*-(DQ)^\top DQ.
\]
The right-hand side has at least $\ell$ negative directions. In particular $h_b\ge\max(1,m+1-b)$. For $u\in\mathcal N$, $S(X)Qu=0$ since both $DQu$ and $DKQu$ vanish.

For the upper witness choose $\ell$ active coordinates, with coordinate inclusion $U\in\R^{m\times\ell}$ and diagonal $D_I=U^\top D_0 U$. For $0\preceq Z\preceq\varepsilon I_\ell$ use
\[
 X(Z)=K+\diag(-\varepsilon U D_IU^\top,UZU^\top,0).
\]
These changes respect both slacks. The first and last coordinate blocks together (index set $P$, dimension $m+1$), the active second coordinates (index set $T$, dimension $\ell$), and the vectors $Q\mathcal N$ form a basis. In it the residual is the direct sum of the $(P,T)$ compression and $m-\ell$ zeros. Its $P,P$ pivot $H$ is independent of $Z$. The inactive first coordinates and the last coordinate have a positive compression of dimension $m-\ell+1$. The active first coordinates and last coordinate have, after division by $\varepsilon$, the matrix
\[
 \begin{pmatrix}\mathbf1\mathbf1^\top-I_\ell/2&\mathbf1\\\mathbf1^\top&0\end{pmatrix}
 +\diag(\varepsilon I_\ell-\varepsilon D_I^2,\varepsilon).
\]
The first term has $\ell$ negative eigenvalues of magnitude at least $1/2$ by the calculation in Lemma~\ref{lem:test}; the perturbation norm is at most $\varepsilon+\varepsilon h^2<1/2$. Thus $H$ has inertia $(m-\ell+1,\ell,0)$. At $Z=0$, the full second block and last coordinate supply $m+1$ positive directions; the lower bound on negative directions and the kernel above give inertia $(m+1,\ell,m-\ell)$. At $Z=\varepsilon I_\ell$, the active first and second coordinates and last coordinate have the same compression as $S(X_*)$ on those indices. The norm comparison in Lemma~\ref{lem:test} restricted to those coordinates gives $2\ell$ negative directions. The full inertia is therefore $(m-\ell+1,2\ell,m-\ell)$.

Write the $(P,T)$ residual at $Z=0$ as $\begin{pmatrix}H&R_*\\R_*^\top&P_*\end{pmatrix}$, and let $J_0=X(0)_{PT}$, $M_0=X(0)_{TT}$. The Schur complement of the invertible, possibly indefinite $H$ is
\begin{align*}
 f(Z)&=P_f-F_0Z-ZF_0^\top-ZG_0Z,\\
 P_f&=P_*-R_*^\top H^{-1}R_*,\\
 F_0&=M_0-R_*^\top H^{-1}J_0,\\
 G_0&=I_\ell+J_0^\top H^{-1}J_0.
\end{align*}
The endpoint inertias give $f(0)\succ0$ and $f(\varepsilon I_\ell)\prec0$. For symmetric $E,Z$, putting $\Delta=E-Z$ and $A_f=F_0+(E+Z)G_0/2$ yields
\[
 f(E)-f(Z)=-A_f\Delta-\Delta A_f^\top.
\]
No definiteness of $G_0$ is required. As in Theorem~\ref{thm:repair}, variation of constants for this Lyapunov difference equation preserves order between sub- and supersolutions. The flow $Z'=f(Z)$ from $0$ is bounded by $0,\varepsilon I_\ell$, hence exists globally. Comparison with its time translates gives monotonicity, so it converges in norm to a limit $Z_*$ with $f(Z_*)=0$ (integrate the equation over unit time intervals and pass to the limit). This is an existence proof, not a computed general Riccati solution. Inertia additivity now gives $(m-\ell+1,\ell,m)$ for the full residual. Choose $\ell=\min(b,m)$ and use $K$ for $\ell=0$ to obtain equality. Exact unit padding adds only zero eigenvalues.

For an admissible pair with $g=k-q>0$, use the odd core with $m=g$, then $q-1$ fixed unit channels with $C=2$ and $p-(2g+q)$ fixed unit channels with $C=1$. The fixed channels cannot couple to a change and add only constant positive or zero residuals. When $g=0$, use the singleton example from Section~\ref{sec:lattice}. This gives the claimed profiles with rational input. Theorem~\ref{thm:profile-stability} preserves the entire profile under sufficiently small rational outer widening; its strict-feasibility conclusion applies. No explicit general numerical widening radius for the odd-core profile is obtained here.
\end{proof}

\section{Non-unit decreases of the correction hierarchy}\label{sec:nonunit}
The linear profiles of Theorem~\ref{thm:extremal-profile} are not the only possible profiles. In the following construction use the odd core of \eqref{eq:core}, renaming its small scalar $s$ to $e$, to distinguish it from the fixed-null coupling rank. Keep $K,L,B,X_*$ and $Q$ unchanged, but replace the second moment as follows. Write $z_0$ for the last unit coordinate vector and $Q'$ for the first $m-1$ columns of $Q$.
\begin{theorem}[Non-unit jumps in all sufficiently large dimensions]\label{thm:nonunit}
For every integer $m\ge2$, there are rational data with $(p,r,s)=(2m+1,2m,1)$, $k=m+1$, $q=1$, and $h_{m-1}=1$. In particular, for $p=5$ the complete profile is $(3,1,1,1,1,1)$. A drop of at least two is possible in every $p\ge5$ and in no smaller dimension. Such a drop is also possible with strictly positive width and a strictly feasible interior point.
\end{theorem}
\begin{proof}
With the notation just specified, let
\begin{gather*}
 H=X_*^2-K^2=e(KD+DK)+e^2D^2,\quad Z=[Q',z_0],\\
 M=Z^\top H Z,\quad U=HZ,\quad S_0=H-UM^{-1}U^\top,\quad C=K^2+S_0.
\end{gather*}
The comparison in Lemma~\ref{lem:test}, with the residual term omitted, gives $\|H/e-M_\infty\|<1/16+1/256<1/2$, so $H$ has inertia $(2m,1,0)$ (positive, negative, zero). Here and below $D$ in this construction is the unscaled diagonal matrix of \eqref{eq:core}. Direct multiplication using \eqref{eq:expose} gives
\begin{align*}
 M&=\begin{pmatrix}P&g\\g^\top&0\end{pmatrix},\\
 P&=\diag(2e(d_i+t^2)+e^2(d_i^2+t^2))_{i<m}\succ0,\\
 g_i&=-e v_i(d_i+1),\qquad \gamma=g^\top P^{-1}g>0.
\end{align*}
The inertia of $M$ is $(m-1,1,0)$. Extending $Z$ to a basis and taking the Schur complement shows $S_0\succeq0$, $\rank S_0=m+1$, and $\ker S_0=\operatorname{im} Z$. At $X_*$ the residual is $-UM^{-1}U^\top$ of inertia $(1,m-1,m+1)$. In fact with $w=(P^{-1}g,-1)^\top$ and $U_Q=HQ'$ we have
\[
 M^{-1}=\diag(P^{-1},0)-ww^\top/\gamma,\quad
 Y=U_QP^{-1}U_Q^\top\succeq0,
\]
so $S(X_*)+Y=(Uw)(Uw)^\top/\gamma$ has rank one and $Y$ has rank $m-1$. All these matrices are rational.

We verify the original minimum on the \emph{full} Loewner interval. Set $W'=Q'Q'^\top$; it annihilates $S_0$. For any admitted $X=K+\Delta$, put $P_-=E+\Delta$, $P_+=F-\Delta$, with $E,F$ the slacks in \eqref{eq:core}. Both are PSD and $\Delta z_0=0$. Feasibility gives
\begin{align*}
0&\le\tr(W'S(X))=-\tr((KW'+W'K)\Delta)-\tr(W'\Delta^2),\\
\tr((KW'+W'K)\Delta)&=2\sum_{i<m}(P_+)_{ii}+2t^2\sum_{i<m}(P_-)_{m+i,m+i}\ge0.
\end{align*}
The indicated diagonals and rows vanish; the opposite original slacks have zero rows on these coordinates. Thus $\Delta$ is supported on the last minus/plus pair. The fixed zero residual diagonal at $z_0$ forces its whole residual row to vanish, giving $z_0^\top K\Delta=0$. On the remaining pair the row of $K$ is $(v_m,-v_m/t)$, so $\Delta=\alpha(1,t)(1,t)^\top$ there. The lower plus and upper minus slack diagonals imply $\alpha t^2\ge0$ and $-\alpha\ge0$. Hence $X=K$ is the unique feasible point. Thus $k=m+1$, and $q\ge1$ by Proposition~\ref{prop:upper}; the displayed test shows $q=h_{m-1}=1$. The width is $2m$ and the fixed compression is zero on $z_0$, with nonzero coupling row $(v^\top,-v^\top/t)$.

For $m=2$ the profile follows by monotonicity. For larger $m$, the first $m-1$ decreases sum to $m$, so at least one exceeds one; the intermediate values are not thereby determined. The universal gap bound excludes such a drop for $p\le4$. Append fixed unit channels of zero residual to the five-channel example to realize a drop of two in any $p\ge5$; width support forces the cross changes to vanish. Theorem~\ref{thm:profile-stability} preserves the whole profile under sufficiently small full widening and gives strict feasibility. This last operation need not preserve $r,s$.
\end{proof}
The companion archive also includes an exact five-channel fixture with smaller constants:
\[ (d_1,d_2)=(1,16),\quad t=32,\quad e=1/65536,\quad K_{zz}=128. \] Its rational audit checks the positive endpoint and the inertia of $H$ directly. No spectral rounding is needed.

\begin{proposition}[One-unit enclosure for the original weak-coupling core]\label{prop:weak-profile}
For the weak-coupling core in Theorem~\ref{thm:coupling-sharp}, before the replacement of $S_0$ in Theorem~\ref{thm:nonunit},
\[
 \max(1,m-b)\le h_b\le\max(1,m+1-b),\qquad h_0=m+1.
\]
The lower bound also holds for the modified core of Theorem~\ref{thm:nonunit}.
\end{proposition}
\begin{proof}
Both residual anchors have kernel $\operatorname{span}(Q',z_0)$. For a band change $\Delta$, write its two active diagonal blocks as $\Delta_{11},\Delta_{22}$. The slack constraints give $-\Delta_{11},\Delta_{22}\succeq0$. Put $T_0=-\Delta_{11}+t^2\Delta_{22}$, $\mathcal A=\operatorname{im}T_0$, $\mathcal N_0=\ker T_0$, $a_0=\dim\mathcal A$. Put $\eta=1$ if $\mathcal N_0$ has a vector with nonzero last component, and $\eta=0$ otherwise. PSD slack support implies that $\Delta$ annihilates both copies of $\mathcal N_0$ and $z_0$. The residual compression on those two copies equals the anchor compression, with positive index $m-a_0+\eta$ (its kernel consists of $Qu$ with $u\in\mathcal N_0\cap e_m^\perp$, where $e_m$ is the last unit vector of $\mathbb R^m$). On $Qu$ for $u_m=0$ the residual form is $-2u^\top T_0u-\|\Delta Qu\|^2$. If $\eta=1$, projection of $e_m^\perp$ onto $\mathcal A$ is surjective, giving $a_0$ negative directions. If $\eta=0$, the subspace $\mathcal A\cap e_m^\perp$ gives $a_0-1$ negative directions. In the latter case the cross row at $z_0$ cannot vanish: otherwise $\Delta(v,-v/t)^\top=0$, and the two block equations give $v^\top\Delta_{11}v=t^{-2}v^\top\Delta_{22}v$. The opposite signs force $v\in\mathcal N_0$, contradicting $v_m>0$ and $e_m\in\mathcal A$. The cross row vanishes on both copies of $\mathcal N_0$; after eliminating their positive compression, a nonzero cross row at a zero diagonal supplies an additional positive direction. In both cases $n_+\ge m-a_0+1$, $a_0\le n_-+1$. With $q=1$ this proves the lower envelope.

For the original residual only, choose a coordinate set $I_0$ of size $a_0\ge1$ containing $m$. Fix the minus change to $-e\diag(d_i)_{i\in I_0}$ on this set and vary the active plus change $Z_1$ from $0$ to $eI_{a_0}$ in Loewner order. These changes are admitted. The inactive $Q$ columns are in the kernel of the full residual throughout. Pivot on all first coordinates and $z_0$; this block is independent of $Z_1$. Its active first-and-last compression, divided by $e$, differs from $\begin{pmatrix}\mathbf1\mathbf1^\top-I/2&\mathbf1\\\mathbf1^\top&0\end{pmatrix}$ by less than $1/2$ in norm, by the comparison of Lemma~\ref{lem:test} and the anchor residual norm bound $2e^2$. Hence it has $a_0$ negative directions. Inactive first coordinates contribute $m-a_0$ positives; the fixed zero diagonal with nonzero cross row supplies another, so the pivot has inertia $(m-a_0+1,a_0,0)$.

At $Z_1=0$ the full plus compression is positive definite and the cross row at $z_0$ to the active minus coordinates is nonzero while that to the plus block is zero. Elimination of the plus block therefore gives at least one additional positive direction. Counting the pivot negatives and the inactive kernel gives inertia $(m+1,a_0,m-a_0)$. At $Z_1=eI_{a_0}$ the active first/plus/last compression has inertia $(1,2a_0,0)$ by the same comparison with the restricted $-M_\infty$; the lower bound above and the inactive kernel give full inertia $(m-a_0+1,2a_0,m-a_0)$. Remove the fixed pivot and the inactive kernel. The remaining Schur expression has the Riccati form of the proof of Theorem~\ref{thm:extremal-profile}, with symmetric (not necessarily positive) quadratic coefficient, and is positive definite at $0$ and negative definite at $eI_{a_0}$. The same bounded monotone flow supplies a zero of that expression. The resulting inertia is $(m-a_0+1,a_0,m)$. Thus every budget $1\le b\le m$ admits the upper witness with $a_0=b$, and monotonicity handles the larger budgets. This is an existence proof, not a computed matrix root or a determination of the intermediate values.
\end{proof}

\section{Composition of correction budgets and window extrema}\label{sec:window}
For clarity write $h_b(C)$ to display the dependence on the final moment, while holding the interval fixed. Extend the profile by $h_b=q$ for $b\ge p$. Define $F(p,r,\ell)$ as the maximum of $h_A-h_{A+\ell}$ over all feasible data of dimension $p$, width rank $r$, and $0\le A\le p-\ell$; let $F(p,\ell)$ omit the width restriction. These maxima exist as attained integer values in a finite range, not by compactness of the parameter space of all data. In particular $J(p)=F(p,1)$.
\begin{theorem}[Budget composition and first-window reduction]\label{thm:absorb}
For integers $A,b\ge0$,
\begin{equation}\label{eq:absorb}
 h_{A+b}(C)=\min_{Y\succeq0,\ \rank Y\le A}h_b(C+Y).
\end{equation}
For $0\le\ell\le p$, the maxima $F(p,r,\ell)$ and $F(p,\ell)$ are attained at starting budget zero. The maximum at a prescribed starting index is nonincreasing in that index. In particular $J(p)=\max(h_0-h_1)$ over all feasible $p$-dimensional data.
\end{theorem}
\begin{proof}
For any $Y\succeq0$ of rank at most $A$, positive inertia cannot decrease under addition of $Y$. Intersection of a negative subspace with $\ker Y$ shows $n_-(S_C(X))\le n_-(S_C(X)+Y)+A$. Thus $h_j(C+Y)\ge h_{A+j}(C)$ for every $j$. Choose $X$ attaining $h_{A+b}(C)$ of inertia $(u,v,w)$. Cancel $\min(A,v)$ negative spectral terms by a PSD update of that rank. The positive index stays $u$ and the negative index becomes $\max(0,v-A)\le b$. This gives equality at $b$ and proves \eqref{eq:absorb}, without requiring the correction set itself to be compact. Rational residuals permit the same cancellation by symmetric congruence to a rational diagonal form.

For an arbitrary window starting at $A$, choose the correction in \eqref{eq:absorb} with $b=\ell$. Then $h_0(C+Y)\ge h_A(C)$ and $h_\ell(C+Y)=h_{A+\ell}(C)$. The auxiliary data remain feasible (the old feasible point survives the PSD increase), and $p,r,L,B$ are unchanged. The first window of the auxiliary data is at least as large as the original window. The reverse comparison of maxima follows because the first window is included in the allowed class. For starting indices $A_2\ge A_1$, absorb $A_2-A_1$ with target $A_1+\ell$ and use the same inequality at $A_1$. None of these comparisons is pointwise in a fixed original band. The correcting update selected for one target need not give equality at other targets.
\end{proof}
Monotonicity and splitting a window give $F(p,r,\ell_1+\ell_2)\le F(p,r,\ell_1)+F(p,r,\ell_2)$ when the sum of the lengths is at most $p$, and $F(p,r,\ell)\le\ell F(p,r,1)$. The fixed-null coupling rank need not be preserved by the update; Section~\ref{sec:coupled-window} addresses that restriction.

\begin{theorem}[Quantitative window bounds]\label{thm:window-bounds}
Let $M(p,r)=\min\{\lfloor r/2\rfloor,\lfloor(p-1)/2\rfloor\}$. For $1\le\ell\le p$,
\begin{equation}\label{eq:window-bound}
 \min\{M(p,r),2\ell,\lfloor(p+\ell)/3\rfloor\}\le F(p,r,\ell)\le M(p,r).
\end{equation}
The lower witnesses may be rational. For $\ell=0$, $F=0$. The same bounds hold without the width restriction by taking $r=p$.
\end{theorem}
\begin{proof}
The upper bound is \eqref{eq:width-sharp}. Write $g$ for the left side. For $g=0$ use trivial feasible data; for $g=1$ use the three-channel strong-coupling core of Theorem~\ref{thm:coupling-sharp} with one negative direction. For $2\le g\le\ell$ use the non-unit core of Theorem~\ref{thm:nonunit} with $m=g$, dimension $2g+1$, width $2g$, and negative budget $g-1$. Its gap is $g$. If $g>\ell$, put $c=g-\ell$. Then $1\le c\le\ell$, $g\ge2c$, and $2g+c=3g-\ell\le p$. Choose $c$ integers $m_i\ge2$ summing to $g$ and use their non-unit cores. Each has unique feasible midpoint and disjoint original slack ranges. In the full coupled interval any feasible midpoint has feasible diagonal blocks, since $C_i-X_{ii}^2=(C-X^2)_{ii}+\sum_{j\ne i}X_{ij}X_{ji}\succeq0$. These blocks therefore equal their anchors, and PSD slack support and disjoint local slack ranges force every cross change to vanish. Thus $k=g+c$. A block-diagonal test has positive count $c$, negative count $g-c=\ell$, and is admitted. The decrease is at least $g$; no additivity of general coupled optimization is assumed.

Pad with exact fixed unit channels to dimension $p$. To obtain width $r\ge2g$, widen by $\delta\Pi$ on both sides, where $\Pi$ is the projection on the active coordinates and $r-2g$ additional fixed directions. By Theorem~\ref{thm:profile-stability} sufficiently small full widening preserves all profile values. The partially widened interval lies between the old and fully widened intervals, so it also preserves them. Choose a sufficiently small positive rational $\delta$. This realizes the specified width but supplies no explicit widening radius for this packing. Full widening gives the unrestricted case.
\end{proof}
Thus $F(p,r,p)=M(p,r)$; saturation is guaranteed whenever $2\ell\ge M$ and $p+\ell\ge3M$. For one-step jumps, $J(p,r)=M(p,r)$ if $M\le2$, including $r\le5$. Without a width restriction this gives $J(1)=J(2)=0$, $J(3)=J(4)=1$, $J(5)=J(6)=2$. Also $F(10,2)=4$ in the unrestricted notation. No upper bound of two on $J(p)$ for $p\ge7$ follows.

\section{Coupling-preserving absorption and sharp window regimes}\label{sec:coupled-window}
Retain the intrinsic parameters of Section~\ref{sec:width-coupling}, including $a=\rank G_N$ and $J$ the map from the active space to the fixed-null space (not the scalar maximum jump $J(p)$). At an admitted $X$ write $t_D=\rank JD$ for $D=X-K$. For the following statement, a restriction with a specified domain as a map differs from a quadratic-form compression.
\begin{lemma}[Minimum loss of fixed null directions]\label{lem:null-loss}
For $S=S_C(X)$ of inertia $(u,v,w)$ and target negative cap $\beta\ge0$ an integer, set $d=(v-\beta)_+$ and $c=(t_D-\beta)_+$, where $(x)_+=\max(0,x)$. There is a PSD correction $Y$ satisfying
\begin{gather*}
 \rank Y=d,\quad n_+(S+Y)=u,\quad n_-(S+Y)=\min(v,\beta),\\
 \rank(Y|_{\mathcal Z})=c,\qquad a'=a+c,\quad s'=s-c.
\end{gather*}
Here the restriction in the rank of $Y$ is a quadratic compression, and primed intrinsic ranks refer to the corrected endpoint. Both rank costs are individually minimal among PSD corrections attaining the negative cap, even without demanding preservation of $u$.
\end{lemma}
\begin{proof}
For any PSD update the new fixed-null space is $\mathcal Z'=\mathcal Z\cap\ker Y$ by PSD support. Write $c_Y=\operatorname{codim}_{\mathcal Z}\mathcal Z'=\rank(Y|_{\mathcal Z})$. On $\mathcal Z'$ the new residual map equals the old one and the quadratic form vanishes. Its map rank is at least $t_D-c_Y$; the paired-pivot inertia identity in Lemma~\ref{lem:width-reduction} implies at least that many negative directions. Thus $c_Y\ge c$. Intersection of a negative space with $\ker Y$ gives $\rank Y\ge d$.

To attain both, choose $z_i$, $1\le i\le t_D$, a basis of a complement of $\mathcal Z\cap\ker S$ in $\mathcal Z$. Choose partners $w_i$ with $z_i^\top S w_j=\delta_{ij}$, possible because the row functionals are independent. Replace $w_i$ by $w_i-\tfrac12\sum_j z_j(w_j^\top S w_i)$, so the partner Gram vanishes while the pairings remain the identity. The pair span has invertible Gram $\begin{pmatrix}0&I\\I&0\end{pmatrix}$. Split off its $S$-orthogonal complement, including a basis for $\mathcal Z\cap\ker S$. There are $t_D$ hyperbolic planes and a remaining form with $v-t_D$ negative and $u-t_D$ positive directions. Cancel $\min(d,v-t_D)$ negative diagonal entries of a congruence diagonalization of that remaining form by PSD diagonal additions. Cancel the remaining $c$ negatives in the planes by the rank-one addition $\frac12(1,-1)^\top(1,-1)$ to each selected plane. Each corrected plane is PSD of rank one. Pull back the block additions by inverse congruence. This PSD update has rank $d$, compression rank $c$ on $\mathcal Z$, and unchanged positive index. It annihilates the specified radical $\mathcal Z\cap\ker S$, including $\ker(J^\top:\mathcal Z\to\mathcal V)$ since $S|_{\mathcal Z}=-DJ^\top$. Thus $J^\top$ restricted to the new null space loses exactly $c$ ranks. All these basis operations can be rational for rational data and a rational basis of $\mathcal Z$.
\end{proof}
More generally an arbitrary PSD update has $s'=s-c_Y+c_0$ and $a'=a+c_Y$, where $c_0$ is the codimension in $\ker J^\top$ of its intersection with $\ker Y$. These follow by rank-nullity on $\mathcal Z'$; hence $a'+s'\ge a+s$, $\max(0,s-\rank Y)\le s'\le s$.

\begin{theorem}[Coupled window bounds and exact regimes]\label{thm:coupled-window}
Fix admissible $(p,r,s)$. Let $F_0(p,r,s,\ell)$ maximize $h_0-h_\ell$ in that class. Let $F_*(p,r,s,\ell)$ maximize $h_A-h_{A+\ell}$ over all allowed starts and data. Put
\[
 U(p,r,s,\ell)=\min\{r-s,\lfloor(r-s+\min(s,\ell))/2\rfloor,\lfloor(p-1)/2\rfloor\}.
\]
Then for $\ell\ge1$ and $A+\ell\le p$,
\begin{equation}\label{eq:window-drift}
 h_A-h_{A+\ell}\le\min\{g(p,r,s),U(p,r,\max(s-A,\min(s,\ell)),\ell)\}.
\end{equation}
If $\ell\ge s$, $F_*=F_0$, also when $a$ is prescribed in a nonempty class. For $s\ge1$,
\begin{equation}\label{eq:coupled-window-bound}
 \min\{U,2\ell,\ell+s\}\le F_0(p,r,s,\ell)\le U,
\end{equation}
with rational lower witnesses having $a=0$. In particular the bounds agree if $U\le\min(2\ell,\ell+s)$.
\end{theorem}
\begin{proof}
Choose a test attaining $h_{A+\ell}$ with negative count $v\le A+\ell$ and $t_D\le\min(s,v)$. Lemma~\ref{lem:null-loss} at $\beta=\ell$ gives rank cost at most $A$, $s'\ge\max(s-A,\min(s,\ell))$, and $a'+s'=a+s$. Theorem~\ref{thm:absorb} gives $h_0(C+Y)\ge h_A(C)$ and $h_\ell(C+Y)=h_{A+\ell}(C)$. Apply the first-window upper bound $U$ from \eqref{eq:coupling-budget} and \eqref{eq:gap} to the corrected problem; $U$ is nonincreasing in $s$. The original gap bound \eqref{eq:coupling-sharp} also applies. This proves \eqref{eq:window-drift}. If $\ell\ge s$ the constructed correction has $c=0$ and preserves $s,a$, proving the equality of the maxima.

For the lower bound assume $s\ge1$, write $j=r-s$ and $g=\min(U,2\ell,\ell+s)$. In this class $p\ge r+s$ so the dimension cap is redundant in $U=\min(j,\lfloor(j+\min(s,\ell))/2\rfloor)$. For $g>0$ choose an integer $c_*$ in
\[
 \max(1,g-\ell,2g-j)\le c_*\le\min(s,g,\ell).
\]
This interval is nonempty by the bounds defining $g$. Choose $c_*$ positive integers $m_i$ summing to $g$, making exactly $\min(c_*,g-c_*)$ of them at least two. Use the strong-coupling core of size one for $m_i=1$, and the core of Theorem~\ref{thm:nonunit} for $m_i\ge2$. Their total dimension, width and coupling ranks are $(2g+c_*,2g,c_*)$. The anchor rank is $g+c_*$; the block-diagonal test has positive count $c_*$ and negative count $\max(c_*,g-c_*)\le\ell$.

Append $s-c_*$ locked pairs, each with $K=\begin{pmatrix}4&1\\1&4\end{pmatrix}$, $C=K^2$, $L=K$, $B=K+\diag(0,1/2)$. Each has coupling and width rank one, zero residual and unique feasible point by its fixed-null cross-row constraint. Append $j-2g+c_*$ one-sided active scalars $K=C=L=1,B=2$, and $p-r-s$ fixed unit channels. These counts are nonnegative. All padding blocks have disjoint slack ranges, unique feasible point and zero residual. The same principal-block and slack-support argument as in Theorem~\ref{thm:window-bounds} rules out all coupled feasible changes; ranks $p,r,s$ are as prescribed and $a=0$. The test shows a drop of at least $g$. If $g=0$, use only $s$ locked pairs, $j$ active scalars and the fixed padding. This proves the lower bound with rational data and no widening. The asserted exact regimes follow by comparison with the upper bound.
\end{proof}
For $s\ge1,\ell=1$, $U=\min(j,\lfloor(j+1)/2\rfloor)$ and the first-window maximum equals $U$ when $j\le4$. If also $s=1$, this determines the maximum over all starts. No claim of equality for every class with $s>\ell$, or of sharpness for a prescribed positive $a$, is made.

\section{Geometric and spectral obstructions to larger jumps}\label{sec:jump-geometry}
\begin{proposition}[Necessary structure of a saturated odd first jump]\label{prop:saturated-jump}
If $p=2m+1$ admits $h_0-h_1=m$ with $m\ge1$, then $k=m+1$, $q=h_1=1$. There exist a feasible trace-minimal anchor $K$ with $\rank S(K)=m+1$, $\rank(K-L)=m$, and a minimizing test $X$ of inertia $(1,1,2m-1)$ for $S(X)$. The change $D=X-K$ has $n_-(D)=m$ and $\rank D\in\{2m,2m+1\}$. The only possibilities for $(r,a,s)$ are $(2m+1,0,0)$, $(2m,1,0)$ and $(2m,0,1)$.
\end{proposition}
\begin{proof}
Write $u=h_1$. The gap and $2k-q\le p$, $q\le u$ imply $2m+u\le p$, so $u\le1$. A positive gap excludes $q=0$ and forces $u=q=1,k=m+1$. The negative count of a minimizing test must equal one, since a feasible test cannot give that drop. The proof of Proposition~\ref{prop:upper} applies to any admitted test, with $q$ replaced by its positive count $u$. For $K$ supplied by Lemma~\ref{lem:trace}, $m\le n_+(K-X)\le\rank(K-L)\le p-\rank S(K)\le m$. All these bounds are equalities. Lemma~\ref{lem:width-reduction} gives $\rank D\ge2m$, so $r\ge2m$. If $r=p$, the fixed space is absent. If $r=2m$, the fixed space has dimension one. Equation~\eqref{eq:width-point} gives $a+t_D\ge1$ and $a+t_D\le u=1$. Thus either $a=1,s=t_D=0$ and the active Schur residual has inertia $(0,1,2m-1)$, or $a=0,t_D=s=1$ and $H(D)$ of Proposition~\ref{prop:coupling} is identically zero as a quadratic form on $\ker JD$ (dimension $2m-1$). These are necessary, not sufficient, conditions.
\end{proof}

\begin{theorem}[Minimal-width two-point band and projection graph form]\label{thm:graph-band}
For any feasible $K$ and admitted $X$ in a band, let $D=X-K$, $a_D=n_-(D)$, $c_D=n_+(D)$, $d_D=a_D+c_D$. There is a subband $[L_0,B_0]\subseteq[L,B]$ containing both points, with width $W_0=B_0-L_0$ of rank $d_D$ and range $\operatorname{im}D$. This width rank is the smallest possible for any band containing both points. If the two points attain $k$ and $h_b$, respectively, the subband preserves these two optima.

In orthonormal coordinates on its width support and after normalization of the width to identity, the lower slacks of $K,X$ are orthogonal projections $P,Q$ of ranks $a_D,c_D$ with complementary ranges. Up to an orthogonal change of basis,
\begin{equation}\label{eq:graph-band}
 P=\diag(I_{a_D},0_{c_D}),\quad Q=\binom{T}{I}(I+T^\top T)^{-1}(T^\top,I),
 \qquad T\in\mathbb R^{a_D\times c_D}.
\end{equation}
Conversely these projections, embedded by any full-column-rank $p$ by $d_D$ matrix $H_0$, parametrize the two-point subbands of this form via $K-L_0=H_0PH_0^\top$, $B_0-K=H_0(I-P)H_0^\top$ and $D=H_0(Q-P)H_0^\top$, subject to $L_0\succ0$.
\end{theorem}
\begin{proof}
Use $E=K-L,F=B-K$. Apply Lemma~\ref{lem:clip} separately to $(E,E+D)$ and $(F,F-D)$, obtaining common lower clips $Z_-,Z_+$. Put $E_0=E-Z_-$, $F_0=F-Z_+$ and $L_0=K-E_0,B_0=K+F_0$. Then $E_0,E_0+D,F_0,F_0-D$ are PSD with ranks $a_D,c_D,c_D,a_D$, respectively. The new band lies inside the original and contains both points. Every null vector of $W_0=E_0+F_0$ is killed by all four slacks (the other pair also sums to $W_0$), hence by $D$. This gives $\rank W_0\ge d_D$, while the sum-of-ranks bound gives the reverse. The same support argument applies to any band containing both points, proving minimality of width rank. Inclusion and retention of the two witnesses prove preservation of the two selected minima.

Normalize on the width support by $W_0^{-1/2}$. The normalized slacks $P$ for $E_0$ and $Q$ for $E_0+D$ lie in $[0,I]$, with their complements given by the other slacks. For each projection candidate the ranks of it and its complement sum to $d_D$, excluding eigenvalues strictly between zero and one. Thus $P,Q$ are orthogonal projections. Their difference is nonsingular on the support and has inertia $(c_D,a_D,0)$ by congruence. Their ranges have zero intersection and complementary dimensions. Rotate $P$ to the stated diagonal; projection of $\operatorname{im}Q$ onto the last $c_D$ coordinates is bijective, giving its graph and \eqref{eq:graph-band}. Conversely those graph spaces are complementary; if $(Q-P)x=0$ then $Px=Qx=0$, forcing $x=0$. The compressions of $Q-P$ on the two ranges are strictly negative and strictly positive, respectively. Its paired eigenvalues from a singular value $\sigma$ of $T$ are $\pm(1+\sigma^2)^{-1/2}$, by the two-by-two block $\begin{pmatrix}-1&\sigma\\\sigma&1\end{pmatrix}/(1+\sigma^2)$; unmatched eigenvalues are $-1$ or $1$. In particular $\det(Q-P)=(-1)^{a_D}/\det(I+T^\top T)$. Embedding gives exactly the asserted original-coordinate slacks and difference, with all slack inequalities verified by the two projections. For $d_D=0$ the band is a singleton; empty blocks use the usual zero-dimensional conventions.
\end{proof}
The graph formula is classical two-subspace geometry \cite{halmos,bottcher}. The two projections are individually orthogonal projections, but their ranges need not be mutually orthogonal. The problem-specific assertion here is the existence of the rank-minimal subband retaining the chosen optima. The graph formula is rational for rational $T,H_0$, but the clips and normalizations for general rational input can be algebraic. This is a description of the band geometry, not a nonorthogonal invariance of the whitened quadratic moment problem. Other profile values can increase on narrowing; the original width and coupling ranks need not be preserved. Proposition~\ref{prop:saturated-jump} and Theorem~\ref{thm:graph-band} reduce existence of an odd saturated first jump to graph bands with $T$ of size $m$ by $m$ or $m$ by $m+1$. In particular for $p=7$ the sizes are $3$ by $3$ and $3$ by $4$; there are still other unbounded parameters, including $K,C,H_0$. No decision of existence follows from this parametrization.

\begin{proposition}[Spectral separation obstruction]\label{prop:spectral-separation}
For any feasible $K$ and admitted $X$, suppose the negative spectral subspace of $D=X-K$ has dimension $a_D>0$, with negative eigenvalue magnitudes $0<d_1\le\cdots\le d_{a_D}$. Let $A_-=(K+X)|_{\mathcal N_-}/2$ be the positive definite compression to that subspace, with condition number at most $\kappa>1$, and let $u=n_+(S(X))$. Then $u\ge1$ and
\begin{gather}
 R_\kappa=\left(\frac{\sqrt\kappa+1}{\sqrt\kappa-1}\right)^2,\qquad
 d_{i+u}/d_i\ge R_\kappa\quad (1\le i\le a_D-u),\label{eq:spectral-spacing}\\
 d_{a_D}/d_1\ge R_\kappa^{\lfloor(a_D-1)/u\rfloor}.
\end{gather}
In particular, $k-u\le a_D\le u(1+\lfloor\log(d_{a_D}/d_1)/\log R_\kappa\rfloor)$. If $A_-$ commutes with the diagonal matrix of magnitudes in its spectral basis (in particular if its condition number is one), then $u\ge a_D$.
\end{proposition}
\begin{proof}
Use an orthonormal negative spectral basis of $D$, and put $P_d=\diag(d_i)$. Compression of the expansion of $X^2-K^2$ gives
\[
 S(X)|_{\mathcal N_-}=S(K)|_{\mathcal N_-}+A_-P_d+P_dA_-.
\]
This needs no invariance of the subspace under $K$ or $X$, because $D$ preserves it. Since the first term is PSD, the Jordan product has at most $u$ positive eigenvalues. Its diagonal is strictly positive, giving $u\ge1$. The commuting case gives strict positivity of the entire product.

For an SPD matrix $M$ with spectral bounds $l,h>0$ and unit vector $x$, write $Mx=bx+z$, $b=x^\top Mx$, $z\perp x$. The PSD polynomial $(M-lI)(hI-M)$ gives $\|z\|^2\le(h-b)(b-l)$, hence $\|z\|/b\le(h-l)/(2\sqrt{hl})$. Cauchy--Schwarz applied to $(Ax)^\top(Px)$ for SPD $A,P$ now implies $AP+PA\succ0$ if
\[
 (\kappa_A-1)(\kappa_P-1)<4\sqrt{\kappa_A\kappa_P},
\]
where $\kappa_A,\kappa_P$ are their spectral condition numbers. In particular this holds for $\kappa_A\le\kappa$ and $\kappa_P<R_\kappa$. Compress the Jordan product to any $u+1$ consecutive magnitude coordinates. The condition number bound on the compression of $A_-$ is unchanged, and $P_d$ preserves these coordinates. Violation of \eqref{eq:spectral-spacing} makes the compressed product PD and supplies $u+1$ positive directions, a contradiction. Iterate over strides of $u$ to obtain the spread bound. Rearrangement gives the bound on $a_D$, and $k-u\le a_D$ follows from the proof of Proposition~\ref{prop:upper} for arbitrary admitted tests. No strict positivity is claimed at equality of the condition-number criterion.
\end{proof}
The Jordan-product positivity criterion in the proof is classical. In condition-number variables $\alpha,\beta>1$, its strict inequality is equivalent to $(\beta-1)/(\beta+1)<2\sqrt{\alpha}/(\alpha+1)$ by squaring and rearranging; compare Gustafson \cite[Corollary~4.4]{gustafson} and the classical Jordan-product bounds \cite{strang,alikakos}. The elementary proof is retained for self-containment. The specific consequence here is the restriction on the ordered negative magnitudes of a moment-band change given the positive inertia of its residual. When $u=1$, nonpositive determinant of every two-by-two compression of the Jordan product also gives
\[
 \frac{|(A_-)_{ij}|}{\sqrt{(A_-)_{ii}(A_-)_{jj}}}\ge\frac{2\sqrt{d_i d_j}}{d_i+d_j}\quad(i\ne j).
\]
In particular the magnitudes are distinct, since a repeated pair would make that positive definite compression of $A_-$ contribute two positive directions. The condition-number threshold for Jordan positivity itself is sharp: take $A$ with diagonal $(\kappa+1)/2$ and off-diagonal $(\kappa-1)/2$, and $P=\diag(1,R_\kappa)$. The determinant of $AP+PA$ is zero with positive diagonal, and changes sign as the second diagonal entry of $P$ increases through $R_\kappa$. This does not establish sharpness for actual moment-band jumps.

For a saturated odd first jump with $m\ge2$, Proposition~\ref{prop:saturated-jump} gives $u=1,a_D=m$, so $d_m/d_1\ge R_\kappa^{m-1}$. In dimension seven, $\kappa\le4$ requires spread at least $81$, while $\kappa\le9$ requires at least $16$. These are necessary exclusions, not sufficient conditions, and no uniform spectral cap is assumed. In particular the present theory leaves
\[
 2\le J(7)\le3
\]
open. Neither the complete shape classification of all budget profiles nor the entire intermediate profile of the original weak-coupling core is established.

\end{document}